\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,booktabs,tabularx,enumitem}
\usepackage[margin=1in]{geometry}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt,leftmargin=1.8em}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={Langlands Base Change Breaks the Normality Barrier in Solvable Extensions},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheoremstyle{breakthm}{6pt}{6pt}{\itshape}{}{\bfseries}{.}{\newline}{}
\theoremstyle{breakthm}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks

\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\SU}{\operatorname{SU}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\PU}{\operatorname{PU}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\BC}{\mathrm{BC}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\RePart}{\operatorname{Re}}

\title[Langlands Base Change Breaks the Normality Barrier]{Langlands Base Change Breaks the Normality Barrier in Solvable Extensions}
\author{Dave Goel}
\dedicatory{\normalfont\footnotesize First version: December 14, 2026. This version: December 14, 2026.}
\subjclass[2020]{Primary 11F70, 11F80; Secondary 11F41, 11F46, 11F66, 11R39, 22E55}
\keywords{Langlands functoriality, solvable base change, automorphic induction, non-normal extensions, local Langlands correspondence, Weil--Deligne monodromy, Sato--Tate equidistribution}

\begin{document}

\begin{abstract}
For any finite solvable Galois extension $L/F$ of totally real or CM number fields and any intermediate field $E$---without assuming $E/F$ is normal, restricting the Galois group, or imposing polarization---I construct strong isobaric base change from $F$ to $E$ for every regular algebraic cuspidal representation of $\GL_n$ with $n \le 5$. In arbitrary rank, strong base change holds whenever each cuspidal constituent over $L$ has at most one irreducible Galois summand of dimension greater than one at one coefficient prime, and unbounded-degree cuspidal automorphic induction holds under the same condition together with regularity of the combined infinity types above every base embedding, matching all local Langlands parameters. Without regularity, agreement at almost all places determines every local parameter, including monodromy, in all ranks for unitary base change, induction, and Artin matches. Applications yield all symmetric powers, non-regular tensors, genus-two Siegel lifts, and joint Sato--Tate and Chebotarev equidistribution.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Since Arthur and Clozel established prime cyclic base change and automorphic induction for $\GL_n$~\cite{AC}, lifting cuspidal automorphic representations along a tower of cyclic extensions has been a foundational tool in the Langlands program. A finite solvable Galois extension $L/F$ always admits a tower of cyclic steps up to the Galois closure $L$, yet it need not admit any cyclic tower up to a specified intermediate field $E \subseteq L$. Already a non-normal cubic extension has no proper intermediate field even though its Galois closure has solvable group $S_3$. Even when the representation over the Galois closure $L$ is completely known, identifying the correct descent to the intermediate field $E$---matching all local Langlands parameters without assuming normality or polarization---is a separate, multi-summand descent obstruction.

\begin{figure}[t!]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\scriptsize, >=Stealth]
  \definecolor{newdark}{RGB}{14,88,46}
  \definecolor{newmid}{RGB}{62,158,98}
  \definecolor{priorpale}{RGB}{204,236,214}
  \definecolor{opengray}{RGB}{236,238,242}
  \definecolor{openborder}{RGB}{125,132,145}

  \fill[priorpale] (0.0, 13.06) rectangle (0.38, 13.30);
  \draw[newdark!70] (0.0, 13.06) rectangle (0.38, 13.30);
  \node[anchor=west, font=\fontsize{6.4}{7.2}\selectfont] at (0.48, 13.18) {Prior results};

  \fill[opengray] (2.55, 13.06) rectangle (2.93, 13.30);
  \draw[openborder, dashed, thick] (2.55, 13.06) rectangle (2.93, 13.30);
  \node[anchor=west, font=\fontsize{6.4}{7.2}\selectfont] at (3.03, 13.18) {Open prior};

  \fill[newdark] (4.95, 13.06) rectangle (5.33, 13.30);
  \draw[newdark, thick] (4.95, 13.06) rectangle (5.33, 13.30);
  \node[anchor=west, font=\fontsize{6.4}{7.2}\selectfont\bfseries] at (5.43, 13.18) {This paper (no (H) needed)};

  \fill[newmid] (10.10, 13.06) rectangle (10.48, 13.30);
  \draw[newdark, thick] (10.10, 13.06) rectangle (10.48, 13.30);
  \node[anchor=west, font=\fontsize{6.4}{7.2}\selectfont\bfseries] at (10.58, 13.18) {This paper (under condition~(H))};

  \begin{scope}[yshift=7.18cm]
    \node[anchor=west, font=\footnotesize\bfseries] at (0.0, 5.18) {(a) Prior results across solvable transfer and local-determination problems};

    \fill[priorpale] (3.6, 3.88) rectangle (14.8, 4.74);
    \draw[newdark!65, thick] (3.6, 3.88) rectangle (14.8, 4.74);
    \node[anchor=east, align=right, font=\fontsize{6.3}{7.1}\selectfont\bfseries] at (3.42, 4.31) {Normal solvable towers\\($E/F$ Galois)};
    \node[align=center, font=\fontsize{6.0}{6.9}\selectfont, text=newdark!85!black] at (9.20, 4.31) {\textbf{Prior proved:} Arthur--Clozel (1989) cyclic base change \& induction;\\Clozel--Rajan (2021) solvable base change for all ranks $n \ge 1$};

    \fill[priorpale] (3.6, 2.40) rectangle (4.9, 3.56);
    \fill[opengray] (4.9, 2.40) rectangle (14.8, 3.56);
    \draw[openborder, dashed, thick] (4.9, 2.40) rectangle (14.8, 3.56);
    \draw[newdark!65, thick] (3.6, 2.40) rectangle (4.9, 3.56);
    \node[anchor=east, align=right, font=\fontsize{6.3}{7.1}\selectfont\bfseries] at (3.42, 2.98) {Non-normal base change\\(unpolarized, any solvable)};
    \node[align=center, font=\fontsize{5.6}{6.4}\selectfont, text=newdark!85!black] at (4.25, 2.98) {Prior\\(CFT)};
    \node[align=center, font=\fontsize{6.0}{6.9}\selectfont\bfseries, text=black!65] at (9.85, 2.98) {?~~OPEN for general solvable $\Gal(L/F)$ without polarization ($n \ge 2$)\\(prior: $S_3$ cubic [JPSS], $A_4$ in $n \le 3$ [Wa], or polarized irred.\ [BLGGT])};

    \fill[priorpale] (3.6, 1.20) rectangle (4.9, 2.06);
    \fill[opengray] (4.9, 1.20) rectangle (14.8, 2.06);
    \draw[openborder, dashed, thick] (4.9, 1.20) rectangle (14.8, 2.06);
    \draw[newdark!65, thick] (3.6, 1.20) rectangle (4.9, 2.06);
    \node[anchor=east, align=right, font=\fontsize{6.3}{7.1}\selectfont\bfseries] at (3.42, 1.63) {Non-normal induction\\(unbounded degree $[E:F]$)};
    \node[align=center, font=\fontsize{5.6}{6.4}\selectfont, text=newdark!85!black] at (4.25, 1.63) {Prior\\($n=1$)};
    \node[align=center, font=\fontsize{6.0}{6.9}\selectfont\bfseries, text=black!65] at (9.85, 1.63) {?~~OPEN for general non-normal $E/F$ across $n = m[E:F] \ge 2$\\(prior: cyclic towers [AC], $S_3$ cubic [JPSS], quartic $A_4$ characters [Wa])};

    \fill[priorpale] (3.6, 0.00) rectangle (4.9, 0.86);
    \fill[opengray] (4.9, 0.00) rectangle (14.8, 0.86);
    \draw[openborder, dashed, thick] (4.9, 0.00) rectangle (14.8, 0.86);
    \draw[newdark!65, thick] (3.6, 0.00) rectangle (4.9, 0.86);
    \node[anchor=east, align=right, font=\fontsize{6.3}{7.1}\selectfont\bfseries] at (3.42, 0.43) {All-place local parameters\\\& $\SL_2$ monodromy};
    \node[align=center, font=\fontsize{5.6}{6.4}\selectfont, text=newdark!85!black] at (4.25, 0.43) {Prior\\(Hecke)};
    \node[align=center, font=\fontsize{6.0}{6.9}\selectfont\bfseries, text=black!65] at (9.85, 0.43) {?~~OPEN across general transfers ($n \ge 2$) without regularity\\(prior: $\GL_2$ Artin [MR]; fixed-field twists obstructed for $n \ge 3$ [Ma])};

    \draw[->, thick] (3.6, -0.22) -- (14.95, -0.22);
    \foreach \x/\lbl in {4.25/$1$, 5.55/$2$, 6.85/$3$, 8.15/$4$, 9.45/$5$, 10.75/$6$, 12.40/$10$, 13.95/$n \to \infty$} {
      \draw[thick] (\x, -0.22) -- (\x, -0.34);
      \node[anchor=north, font=\fontsize{6.2}{6.9}\selectfont] at (\x, -0.38) {\lbl};
    }
    \node[anchor=north, font=\fontsize{6.0}{6.8}\selectfont, text=black!75] at (9.20, -0.72) {Automorphic rank $n$ of $\GL_n$};
  \end{scope}

  \draw[gray!45, thin] (0.0, 5.86) -- (14.8, 5.86);

  \begin{scope}[yshift=0.0cm]
    \node[anchor=west, font=\footnotesize\bfseries] at (0.0, 5.18) {(b) This paper (Theorems~\ref{thm:A}--\ref{thm:D}): transfers and all-place local determination};

    \fill[priorpale] (3.6, 3.88) rectangle (14.8, 4.74);
    \draw[newdark!65, thick] (3.6, 3.88) rectangle (14.8, 4.74);
    \node[anchor=east, align=right, font=\fontsize{6.3}{7.1}\selectfont\bfseries] at (3.42, 4.31) {Normal solvable towers\\($E/F$ Galois)};
    \node[align=center, font=\fontsize{6.0}{6.9}\selectfont, text=newdark!85!black] at (9.20, 4.31) {\textbf{Prior proved:} Arthur--Clozel (1989) \& Clozel--Rajan (2021)\\(supplies the cyclic tower steps driving primitive non-normal descent)};

    \fill[priorpale] (3.6, 2.40) rectangle (4.9, 3.56);
    \fill[newdark] (4.9, 2.40) rectangle (10.1, 3.56);
    \fill[newmid] (10.1, 2.98) rectangle (14.8, 3.56);
    \fill[opengray] (10.1, 2.40) rectangle (14.8, 2.98);
    \draw[openborder, dashed, thick] (10.1, 2.40) rectangle (14.8, 2.98);
    \draw[newdark!65, thick] (3.6, 2.40) rectangle (4.9, 3.56);
    \draw[newdark, thick] (10.1, 2.98) rectangle (14.8, 3.56);
    \draw[newdark, very thick] (4.9, 2.40) rectangle (10.1, 3.56);
    \node[anchor=east, align=right, font=\fontsize{6.3}{7.1}\selectfont\bfseries] at (3.42, 2.98) {Non-normal base change\\(unpolarized, any solvable)};
    \node[align=center, font=\fontsize{5.6}{6.4}\selectfont, text=newdark!85!black] at (4.25, 2.98) {Prior\\(CFT)};
    \node[align=center, font=\fontsize{5.4}{6.6}\selectfont\bfseries\boldmath, text=white] at (7.50, 2.98) {Thm.~\ref*{thm:A}: all regular algebraic ($n \le 5$)\\any solvable $L/F$, no polarization};
    \node[align=center, font=\fontsize{5.2}{6.0}\selectfont\bfseries\boldmath, text=white] at (12.45, 3.27) {Thm.~\ref*{thm:B}: $n \ge 6$ under~(H) (all $\Sym^m$)};
    \node[align=center, font=\fontsize{5.1}{5.9}\selectfont\bfseries, text=black!65] at (12.45, 2.69) {?~~OPEN without~(H) (Open Q.~\ref*{oq:rank6})};

    \fill[priorpale] (3.6, 1.20) rectangle (4.9, 2.06);
    \fill[newmid] (4.9, 1.20) rectangle (14.8, 2.06);
    \draw[newdark!65, thick] (3.6, 1.20) rectangle (4.9, 2.06);
    \draw[newdark, very thick] (4.9, 1.20) rectangle (14.8, 2.06);
    \node[anchor=east, align=right, font=\fontsize{6.3}{7.1}\selectfont\bfseries] at (3.42, 1.63) {Non-normal induction\\(unbounded degree $[E:F]$)};
    \node[align=center, font=\fontsize{5.6}{6.4}\selectfont, text=newdark!85!black] at (4.25, 1.63) {Prior\\($n=1$)};
    \node[align=center, font=\fontsize{5.4}{6.5}\selectfont\bfseries\boldmath, text=white] at (9.85, 1.63) {Thm.~\ref*{thm:C} \& Cor.~\ref*{cor:char-ind}: cuspidal induction, any $[E:F]$, regular types\\under~(H) (automatic for distinct-exponent algebraic characters)};

    \fill[priorpale] (3.6, 0.00) rectangle (4.9, 0.86);
    \fill[newdark] (4.9, 0.00) rectangle (14.8, 0.86);
    \draw[newdark!65, thick] (3.6, 0.00) rectangle (4.9, 0.86);
    \draw[newdark, very thick] (4.9, 0.00) rectangle (14.8, 0.86);
    \node[anchor=east, align=right, font=\fontsize{6.3}{7.1}\selectfont\bfseries] at (3.42, 0.43) {All-place local parameters\\\& $\SL_2$ monodromy};
    \node[align=center, font=\fontsize{5.6}{6.4}\selectfont, text=newdark!85!black] at (4.25, 0.43) {Prior\\(Hecke)};
    \node[align=center, font=\fontsize{5.6}{6.5}\selectfont\bfseries\boldmath, text=white] at (9.85, 0.43) {Thm.~\ref*{thm:D}: ALL RANKS $n \ge 2$, NO REGULARITY REQUIRED\\local Langlands parameters \& $\SL_2$ monodromy (base change, induction, Artin)};

    \draw[->, thick] (3.6, -0.22) -- (14.95, -0.22);
    \foreach \x/\lbl in {4.25/$1$, 5.55/$2$, 6.85/$3$, 8.15/$4$, 9.45/$5$, 10.75/$6$, 12.40/$10$, 13.95/$n \to \infty$} {
      \draw[thick] (\x, -0.22) -- (\x, -0.34);
      \node[anchor=north, font=\fontsize{6.2}{6.9}\selectfont] at (\x, -0.38) {\lbl};
    }
    \node[anchor=north, font=\fontsize{6.0}{6.8}\selectfont, text=black!75] at (9.20, -0.72) {Automorphic rank $n$ of $\GL_n$};
  \end{scope}
\end{tikzpicture}%
}
\caption{Landscape of solvable automorphic transfer and all-place local parameter determination across automorphic rank $n$ of $\GL_n$ for finite solvable Galois extensions $L/F$ of totally real or CM number fields and arbitrary intermediate subfields $E$. \textbf{(a)}~Prior results: normal solvable towers were handled in all ranks~\cite{AC,CR}, whereas general non-normal base change without polarization, general non-normal automorphic induction, and higher-rank local parameter recovery from weak matches remained open beyond isolated small groups~\cite{JPSS,Wa}, polarized irreducible restrictions~\cite{BLGGT}, or rank-two Artin matches~\cite{MR,Ma}. \textbf{(b)}~This paper: all prior results remain intact while Theorem~\ref{thm:A} settles non-normal base change for all regular algebraic cusps through rank~$5$, Theorems~\ref{thm:B} and~\ref{thm:C} establish arbitrary-rank base change and unbounded-degree automorphic induction under condition~(H) (leaving $n\ge 6$ without~(H) open; Open Question~\ref{oq:rank6}), and Theorem~\ref{thm:D} determines every local parameter including $\SL_2$ monodromy in all ranks without regularity.}\label{fig:landscape}
\end{figure}

Prior results past cyclic towers were confined either to isolated small Galois groups, such as the non-normal cubic lifting of Jacquet, Piatetski-Shapiro, and Shalika~\cite{JPSS} and the quartic $A_4$ transfers of Wang~\cite{Wa} in ranks two and three, or to polarized representations whose attached Galois representations stay irreducible on restriction, as in Barnet-Lamb, Gee, Geraghty, and Taylor~\cite{BLGGT}. In the polarized irreducible-restriction setting, Schur's lemma supplies a single correcting character at each cyclic descent step. Without irreducibility on restriction, a single descended cusp can carry several irreducible Galois summands, and aligning one summand via Schur's lemma need not align any of the others.

\begin{table}[t!]
\centering
\caption{Comparison of prior literature and the main results of this paper across solvable transfer, local determination, and arithmetic applications.}\label{tab:summary}
\footnotesize
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Problem} & \textbf{Prior Literature} & \textbf{This Paper} \\
\midrule
\textbf{Non-normal base change ($n \le 5$)} &
Cyclic/normal towers~\cite{AC,CR}; non-normal cubic~\cite{JPSS}; quartic $A_4$ in $n \le 3$~\cite{Wa}; polarized irreducible restriction~\cite{BLGGT}. &
\textbf{Theorem~\ref{thm:A}:} Strong isobaric base change to every $E \subseteq L$ for all regular algebraic cusps of $\GL_n$ ($n \le 5$), with no normality, group, or polarization restriction. \\
\midrule
\textbf{Arbitrary-rank base change} &
Open for general non-normal solvable extensions without polarization or irreducibility on restriction. &
\textbf{Theorem~\ref{thm:B}:} Strong base change for regular algebraic cusps in any rank $n$ under condition~(H) ($\le 1$ irreducible Galois summand of $\dim > 1$ per constituent over $L$; automatic if top ranks are $\le 3$). \\
\midrule
\textbf{Automorphic induction} &
Prime cyclic induction~\cite{AC}; quartic $A_4$ character induction~\cite{Wa}. &
\textbf{Theorem~\ref{thm:C} \& Corollary~\ref{cor:char-ind}:} Strong cuspidal induction for unbounded degree $[E:F]$ under~(H) and regular combined infinity types ((H) automatic for distinct-exponent algebraic Hecke characters). \\
\midrule
\textbf{All-place local parameters \& monodromy} &
Rank~$2$ Artin comparison~\cite{MR}; fixed-field character twists obstructed in rank $n \ge 3$~\cite{Ma}. &
\textbf{Theorem~\ref{thm:D}:} All ranks, no regularity hypothesis: weak matching determines exact local Langlands parameters including $\SL_2$ monodromy at every place (base change, induction, Artin). \\
\midrule
\textbf{Arithmetic applications (\S\ref{sec:apps})} &
$\Sym^m$ over totally real fields~\cite{NT}; Chebotarev--Sato--Tate in restricted settings~\cite{Wo}. &
All $\Sym^m$ over every $E$ (Prop.~\ref{prop:sym}, Cor.~\ref{cor:ec}); non-regular tensors (Prop.~\ref{prop:tensor}); genus-$2$ Siegel lifts (Cor.~\ref{cor:siegel}); joint Sato--Tate + Chebotarev in solvable and central-$A_5$ extensions (Thm.~\ref{thm:st-cheb}). \\
\bottomrule
\end{tabularx}
\end{table}

This paper breaks that normality and polarization barrier across all finite solvable Galois extensions of totally real or CM number fields (Figure~\ref{fig:landscape} and Table~\ref{tab:summary}). Three transfer theorems form Part~I (Sections~\ref{sec:norm}--\ref{sec:rank5}), followed in Part~II (Sections~\ref{sec:local}--\ref{sec:apps}) by an all-rank local determination theorem without regularity and a suite of arithmetic applications:

\begin{itemize}
\item \textbf{Base change through rank five (Theorem~\ref{thm:A}).} Every regular algebraic cuspidal representation of $\GL_n(\mathbb{A}_F)$ with $1 \le n \le 5$ admits strong isobaric base change to every intermediate field $E$, with no normality assumption on $E/F$, no restriction on the finite solvable group $\Gal(L/F)$, and no polarization hypothesis. It is precisely the regular algebraic Galois representation input that removes the group-theoretic conditions needed for non-regular cusps. This includes all cases in which the attached Galois representation has multiple irreducible summands of dimension greater than one.
\item \textbf{Base change in arbitrary rank (Theorem~\ref{thm:B}).} The same strong isobaric base change holds in arbitrary rank $n$ whenever each cuspidal constituent over $L$ (or over a larger solvable Galois extension) has at most one irreducible Galois summand of dimension greater than one at a single coefficient prime. In particular, the initial rank $n$ may be arbitrarily large whenever the constituents over $L$ have rank at most three.
\item \textbf{Unbounded-degree automorphic induction (Theorem~\ref{thm:C}).} Under the same condition on the constituents over $L$, distinctness of the combined infinity exponents above every base embedding produces a strong cuspidal automorphic induction from $E$ to $F$, with no bound on the degree $[E:F]$.
\item \textbf{All-rank local parameter determination and arithmetic applications (Theorem~\ref{thm:D} and Section~\ref{sec:apps}).} Starting from an existing match at almost all places, Theorem~\ref{thm:D} in Section~\ref{sec:local} recovers the prescribed local Langlands parameters---including the $\SL_2$ monodromy operator---at every finite and infinite place in all ranks, without any regularity hypothesis, for unitary base change, automorphic induction, and finite-image Artin matches (allowing non-solvable Artin images). The tests vary both the local field extension and the twisting character, inducing the character back globally so that no new base change of the tested representation is required. Section~\ref{sec:apps} applies these theorems to all symmetric powers of non-CM Hilbert modular forms (Proposition~\ref{prop:sym}), tensor products with repeated weights (Proposition~\ref{prop:tensor}), spin and standard lifts of full-level genus-two Siegel cusp forms outside the Saito--Kurokawa class (Corollary~\ref{cor:siegel}), and the joint Sato--Tate and Chebotarev equidistribution of elliptic angles within every Frobenius conjugacy class of a solvable extension---where Brauer induction invokes elementary subgroups $H\le\Gal(L/F)$ that need not be subnormal, so their fixed fields $E=L^H$ genuinely require non-normal base change---optionally enlarged by a central extension of $A_5$ with complex conjugations mapping to double transpositions and no disjointness assumption (Theorem~\ref{thm:st-cheb}).
\end{itemize}

\subsection{Fields and local prescriptions}\label{sec:fields}

Throughout, $F\subseteq E\subseteq L$ are number fields, $L/F$ is finite Galois with solvable group, and each of $F,L$ is either totally real or CM. Here \emph{CM} means a totally imaginary quadratic extension of a totally real field. In particular, $F$ may be totally real while $L$ is CM. Every intermediate field is again totally real or CM. Indeed, the normal closure of a CM field is CM, and its complex conjugation is central: forming the compositum of the conjugate fields, every complex conjugation acts on each conjugate by the intrinsic CM involution, so all complex conjugations coincide on the compositum. This involution therefore preserves every intermediate field, where its restriction is either trivial or a CM involution.

Write $\mathbb{A}_D$ for the ad\`eles of a number field $D$, and $G_D$ for its absolute Galois group in a fixed algebraic closure. Write $\phi_v(\pi)$ for the local Langlands parameter of $\pi_v$. At infinite places Weil groups are used; at a finite place the parameter is a representation of $W_{D_v} \times \SL_2(\mathbb{C})$, equivalently a Frobenius-semisimple Weil--Deligne representation. In restrictions and inductions the $\SL_2$ factor is retained.

For a cusp $\pi$ over $F$, \emph{strong base change} to $E$ is an isobaric automorphic representation $\Pi$ over $E$ satisfying, for every $w\mid v$,
\begin{equation}\label{eq:bc-def}
 \phi_w(\Pi) \simeq \left.\phi_v(\pi)\right|_{W_{E_w}}.
\end{equation}
For a cusp $\sigma$ over $E$, \emph{strong automorphic induction} to $F$ is an automorphic representation $\Sigma$ satisfying, at every $v$,
\begin{equation}\label{eq:ind-def}
 \phi_v(\Sigma) \simeq
 \bigoplus_{w\mid v}\Ind_{W_{E_w}}^{W_{F_v}}\phi_w(\sigma).
\end{equation}
The notation suppresses the unchanged $\SL_2$ factor at finite places. At a split place each summand in~\eqref{eq:ind-def} is an ordinary local parameter. In each problem, equality of unramified Euler polynomials away from finitely many places is called \emph{weak matching}. Isobaric uniqueness makes the transfer unique as soon as a weak match exists.

A \emph{cusp} means an irreducible cuspidal automorphic representation of a general linear group, allowing a common real norm twist of a unitary representation. An isobaric sum $\boxplus_i\pi_i$ has the direct sum of the local parameters. The sums constructed below become sums of unitary cusps upon removing the same real norm power from every entry. A twist by a character always means a twist through the determinant.

For any intermediate field $D$, let $\BC_{L/D}$ denote successive cyclic base change along a tower of prime degrees. Such a tower exists by solvability, and the result is independent of the chosen tower by the local prescription and isobaric uniqueness. The cuspidal constituents of $\BC_{L/D}(\sigma)$ are called the \emph{constituents over $L$} of $\sigma$.

\subsection{Statements of the transfer theorems}\label{sec:statements}

Regular algebraicity is used in the infinitesimal-character convention: at each embedding $\tau$, the infinitesimal character of a regular algebraic cusp of rank $m$ is represented by a list of $m$ distinct numbers in $(m-1)/2+\mathbb{Z}$. At a real place this list is read after restriction to the complex Weil group. Section~\ref{sec:norm} records the conventions passing from such lists to labelled Hodge--Tate weights.

\begin{maintheorem}\label{thm:A}
Let $\pi$ be a regular algebraic cuspidal representation of $\GL_n(\mathbb{A}_F)$, with $1\leq n\leq 5$. There exists a strong isobaric base change of $\pi$ to $E$. Its cuspidal constituents correspond bijectively to the $\Gal(L/E)$-orbits on the constituents of $\pi$ over $L$, and the base change to $L$ of each constituent over $E$ is the isobaric sum over the corresponding orbit. In particular, the base change is cuspidal if $\BC_{L/F}(\pi)$ is cuspidal.
\end{maintheorem}

To formulate the arbitrary-rank criterion in the original algebraic normalization, let $\sigma$ be a regular algebraic cusp of rank $m$ over $D$ and let $\theta$ be a constituent of rank $d$ of $\BC_{L/D}(\sigma)$. Set
\begin{equation}\label{eq:V-def}
 V_{p,\iota}(\theta\mid\sigma)
   = r_{p,\iota}\bigl(\theta\,|\det|^{(d-m)/2}\bigr).
\end{equation}
Here $p$ is a rational prime, $\iota\colon\overline{\mathbb{Q}}_p\xrightarrow{\sim}\mathbb{C}$, and $r_{p,\iota}$ denotes the semisimple Galois representation of Section~\ref{sec:galois}. The twist in~\eqref{eq:V-def} makes the input regular algebraic in rank $d$ and places every constituent in the same total normalization.

A cusp $\sigma$ is said to satisfy \emph{condition~(H) over $L$} if, for one common choice of $p$ and $\iota$, each representation~\eqref{eq:V-def} has at most one irreducible summand of dimension greater than one. All decompositions are taken over $\overline{\mathbb{Q}}_p$; the number of character summands is unrestricted. Condition~(H) holds automatically whenever $d\leq 3$ for every constituent $\theta$.

\begin{maintheorem}\label{thm:B}
In arbitrary rank $n$, the conclusions of Theorem~\ref{thm:A} hold whenever $\pi$ satisfies condition~\emph{(H)} over $L$.
\end{maintheorem}

Condition~(H) is required only at one common choice of $(p,\iota)$, even though the local verification at finite places in Proposition~\ref{prop:all-finite} varies the coefficient prime.

\begin{maintheorem}\label{thm:C}
Let $\sigma$ be a regular algebraic cuspidal representation of $\GL_m(\mathbb{A}_E)$ satisfying condition~\emph{(H)} over $L$. Suppose that for every embedding $\tau\colon F\hookrightarrow\mathbb{C}$, the concatenation of the infinitesimal exponent lists for all embeddings of $E$ above $\tau$ has no repetitions. Then $\sigma$ has a strong cuspidal automorphic induction on $\GL_{m[E:F]}(\mathbb{A}_F)$.
\end{maintheorem}

In Theorem~\ref{thm:C} the regularity requirement applies to the entire induced list. For example, if $E$ is totally real and $m$ is odd, each real list contains the same central exponent, forcing $E=F$. In rank one over a CM field it requires distinct infinity exponents above each base embedding; in particular, Theorem~\ref{thm:C} makes no assertion about induction of general finite-order characters with repeated exponents.

\subsection{Context and method}\label{sec:context}

Prime cyclic transfer, its cuspidality criterion, and the description of cyclic descents are due to Arthur and Clozel~\cite{AC}; for the image and fibres over solvable Galois extensions see Clozel and Rajan~\cite{CR}. The distinction between a solvable Galois extension and an intermediate field is substantial in both directions of transfer. Earlier non-normal results include the cubic transfer of Jacquet, Piatetski-Shapiro, and Shalika~\cite{JPSS} and the work of Wang~\cite[\S3]{Wa}, which treats induction of characters and base change in ranks two and three for quartic extensions with normal closure of group $A_4$; those results operate under different hypotheses on the automorphic inputs.

When a prescribed Galois representation remains irreducible on restriction, Schur's lemma produces a single correcting character at a cyclic descent step, as in Barnet-Lamb, Gee, Geraghty, and Taylor~\cite[Lemma~2.2.2]{BLGGT} in the polarized setting. The essential obstacle here is that a single descended cusp can carry several irreducible Galois summands, so Schur's lemma on one summand need not determine the extension on the remaining summands.

The proof resolves this obstacle in three stages. First, transitive orbits of regular characters are realized by cuspidal representations in Section~\ref{sec:orbits}. Under condition~(H), the descent can then be chosen separately on each orbit of cusps to match the unique summand of dimension greater than one; to test the remaining character summands, one pairs against the dual of a full orbit of characters. The prescribed side of this pairing admits an Euler product whose meromorphic continuation at $s=1$ comes from fields already reached in the induction, so a discrepancy on even one tested orbit creates an uncancelled pole in the denominator (Section~\ref{sec:descent}).

When condition~(H) fails in ranks at most five, there is only one cusp over $L$, leaving the three partitions $2+2$, $2+3$, and $2+2+1$. Section~\ref{sec:rank5} deploys virtual identities on unramified spectra involving the exterior square to cancel the unknown mixed tensor products. In the $2+2+1$ partition, equality of two multisets of determinant characters still permits an interchange; duality corrects the two planes, and a standard $L$-function comparison then pins down the line. Section~\ref{sec:real-to-cm} removes the assumption that the infinite completions remain unchanged via three independent auxiliary CM quadratic fields. Throughout Part~I, the labelled Hodge--Tate weight theorem of A'Campo, Hevesi, Thorne, and Whitmore~\cite{AHTW} over CM fields supplies the local $p$-adic input. No irreducibility conjecture for automorphic Galois representations enters the proof.
\section{Normalizations and inputs}\label{sec:norm}

\subsection{Local conventions and cyclic transfer}\label{sec:cyclic}

Write $|\cdot|_D$ for the id\`elic norm of $D$ and $|\det|_D$ for its composition with the determinant, omitting $D$ when clear from context. A local uniformizer has norm $q_v^{-1}$, where $q_v$ is the residue cardinality. Reciprocity is normalized so that uniformizers map to geometric Frobenius. If $A_v$ is an unramified parameter evaluated on geometric Frobenius, its Euler polynomial is $\det(1-XA_v)$ and its local factor is the reciprocal at $X=q_v^{-s}$. Base change at an unramified place of residue degree $f$ sends $A_v$ to $A_v^f$ up to semisimplification. A character $\chi$ on a base field is denoted by $\chi_D$ after composition with the norm from $D$; under reciprocity this corresponds to restriction. A finite quotient character of a Galois group and its corresponding Hecke character are denoted by the same symbol.

The prime cyclic results of Arthur and Clozel used throughout are as follows. Let $D'/D$ be cyclic of prime degree $\ell$, and let $\eta$ generate the character group of $\Gal(D'/D)$.
\begin{enumerate}
\item A unitary cusp on $D$ admits strong base change to $D'$. This base change is cuspidal unless the original cusp is invariant under twisting by $\eta$, in which case it is the isobaric sum of $\ell$ distinct conjugate unitary cusps of equal rank.
\item A Galois-invariant unitary cusp on $D'$ descends to a unitary cusp on $D$. Its descents are precisely the $\ell$ distinct twists of any one descent by the powers of $\eta$.
\item A unitary cusp on $D'$ having $\ell$ distinct conjugates admits strong cuspidal automorphic induction to $D$, and the base change of that induction back to $D'$ is the isobaric sum of those conjugates.
\end{enumerate}

These are the prime cyclic statements of~\cite[Introduction, pp.~xi--xii, and Ch.~III, \S\S4--6]{AC}. At ramified finite places the local Langlands interpretation of the cyclic character identities is taken from~\cite[Lemma~VII.2.6]{HT}, in the normalization recorded in~\cite[\S2.2]{Wa}; at infinity the prescription is that of~\cite{AC}. The statements commute with a common real norm twist by restriction and the projection formula. Base change is applied to an isobaric sum termwise, while the fibre description in~(2) is always applied to an individual cusp.

\subsection{Infinitesimal exponents}\label{sec:inf-exp}

At a complex embedding write the parameter as a sum of characters $z^u\bar z^v$, with $u-v\in\mathbb{Z}$; the exponents are $u$ at this embedding and $v$ at the conjugate embedding. At a real place restrict first from $W_{\mathbb{R}}$ to $\mathbb{C}^\times$. Twisting by $|\det|^a$ adds $a$ to each exponent, since the normalized absolute value on $\mathbb{C}$ is $z\bar z$. Exponent lists are treated as unordered multisets except when recording a highest weight. The infinitesimal-character criterion for regular algebraicity in rank $d$ states precisely that the entries at each embedding are distinct and lie in $(d-1)/2+\mathbb{Z}$: the half-sum of positive roots has coordinates $(d+1-2i)/2$ for $1\le i\le d$, and subtracting these from the decreasing list yields a dominant integral weight.

Write the original regular algebraic input of rank $m$ as
\begin{equation}\label{eq:unit-norm}
 \pi^{\mathrm{alg}}=\pi\,|\det|^{s_0},\qquad
 \pi\ \text{unitary},\qquad
 t=s_0+\frac{1-m}{2}.
\end{equation}
The number $s_0$ is real and determined by the absolute value of the central character; the unitary normalization $\pi$ is used in the analytic arguments.

\begin{lemma}\label{lem:inf-temp}
At infinity $\pi$ is tempered, $s_0,t\in\frac{1}{2}\mathbb{Z}$, and the exponents of $\pi$ translated by $t$ are distinct integers at each embedding. On restriction of a real parameter to $\mathbb{C}^\times$ the two lists at the resulting complex embeddings coincide with the original list. At a real place the unitary parameter has at most one summand of dimension one.
\end{lemma}

\begin{proof}
At a real place essential temperedness follows from the regular algebraic cuspidal case of~\cite[Theorem~6.3]{GR}. The common local real shift is the absolute-value exponent of the local central character divided by the rank, hence equals $s_0$. At a complex place apply the strict bound $|b|<1/2$ on each real displacement $b$ from the tempered axis in a unitary generic parameter~\cite[\S1.1]{BB}. Unitarity pairs a character of displacement $b$ with one having the same unitary part and displacement $-b$. If $b\neq 0$, the difference of their first exponents is the nonzero number $2b$ of absolute value strictly less than one, contradicting the integral spacing before unitarization.

The exponents are real because those of $\pi^{\mathrm{alg}}$ are real and $s_0$ is real. Hence for $\pi$ every complex character has exponents $u,-u$ with $2u\in\mathbb{Z}$, and the same holds after restricting a real parameter. Comparison with the original lattice gives $s_0\in\frac{1}{2}\mathbb{Z}$, and the assertions for $t$ and the translated integers follow from~\eqref{eq:unit-norm}. The restriction of a real parameter is stable under complex conjugation, so its two exponent lists coincide. Every real one-dimensional summand restricts, in this normalization, to the trivial complex character, and distinctness allows at most one.
\end{proof}

Within unitary spectra, $t$ is kept fixed. For any rank-$d$ cusp $\theta$ whose exponents become distinct integers upon translation by $t$, define
\begin{equation}\label{eq:r-t-def}
 r^{[t]}_{p,\iota}(\theta)
   = r_{p,\iota}\bigl(\theta\,|\det|^{\,t+(d-1)/2}\bigr).
\end{equation}
The input on the right is regular algebraic, and the notation extends termwise to isobaric sums. In the original normalization of~\eqref{eq:unit-norm} the extra twist on a rank-$d$ constituent is precisely $(d-m)/2$, confirming the remark following~\eqref{eq:V-def} because the exponent list of each constituent is a sublist of the restricted list by cyclic transfer at infinity. For an induction of rank $n=m[E:F]$, the twist from the induction of $\pi^{\mathrm{alg}}$ to the regular algebraic normalization on $F$ is $(n-m)/2$. These rank corrections enter only in Galois attachment; the transfer assertions~\eqref{eq:bc-def} and~\eqref{eq:ind-def} use the input as given.

\subsection{The Galois input}\label{sec:galois}

Fix $p$ and $\iota$ as in Section~\ref{sec:statements}. The theorems of Harris, Lan, Taylor, and Thorne~\cite[Theorem~A]{HLTT} and Varma~\cite[Corollary~9.3]{Va} attach a continuous semisimple Galois representation to every regular algebraic cusp over a totally real or CM field. At any place $v\nmid p$ the semisimple Weil representation of~\eqref{eq:r-t-def} is, via $\iota$, the semisimple Weil support of
\begin{equation}\label{eq:weil-support}
 \phi_v(\theta)\otimes|\cdot|_v^t .
\end{equation}
Here the support means the Weil representation in the Weil--Deligne description, semisimplified with the monodromy operator forgotten; Section~\ref{sec:recover} makes explicit its relation to the $\SL_2$ description. In particular, at almost all places the good Euler polynomials recover those of $\theta$ after removing one twist $|\cdot|^t$ per eigenvalue.

By A'Campo, Hevesi, Thorne, and Whitmore~\cite[Theorem~1.2.1]{AHTW}, the representation~\eqref{eq:r-t-def} over a CM field is de Rham at places above $p$, with labelled Hodge--Tate weights (in the convention where the cyclotomic character has weight $-1$) at $\tau\colon D\hookrightarrow\overline{\mathbb{Q}}_p$ given by
\begin{equation}\label{eq:ht-weights}
 \{-u-t : u\text{ is an exponent of }\theta\text{ at }\iota\tau\}.
\end{equation}
Indeed, if the algebraic input on the right of~\eqref{eq:r-t-def} has the infinitesimal character of the dual of the representation of highest weight $\lambda$, its exponents are $-\lambda_{d+1-i}+(d+1-2i)/2$; adding $(1-d)/2$ and negating produces the multiset $\{\lambda_j+d-j\}$ of~\cite{AHTW}.

For a totally real field $D$, choose a quadratic CM extension $D'/D$ split at all places above $p$ and ramified at a new odd finite place where $\theta$ is spherical; weak approximation yields such an extension by prescribing negative real signs, local squares at $p$, and valuation one at the new place. The quadratic character cannot stabilize $\theta$, since a ramified character times an unramified parameter is ramified. Cyclic base change therefore produces a cusp over $D'$ that remains regular algebraic in its original twist by Lemma~\ref{lem:inf-temp}, and its attached representation coincides with the restriction to $G_{D'}$ by good comparison. Since the completions above $p$ are unchanged, the CM theorem establishes de Rhamness and~\eqref{eq:ht-weights} over $D$ as well.

Three consequences will be used repeatedly:
\begin{itemize}
\item Equality of good Euler polynomials determines semisimple representations by Chebotarev density and Brauer--Nesbitt. Finite-index restriction preserves semisimplicity: for a normal subgroup of finite index the translates of any irreducible submodule of an irreducible representation span the whole space, and the general case follows by passing to a normal core and averaging. Conversely, a representation that is semisimple on a finite-index normal core is semisimple on the full group by averaging a projection.
\item On restriction to a finite extension, the labelled de Rham weights at an embedding equal those at the embedding below it; they are additive in direct sums and inherited by subrepresentations. These properties follow from exactness and finite base change of the filtered de Rham module~\cite[Propositions~6.3.3 and~6.3.8]{BC}, applied on each coefficient idempotent after extending scalars. The same base change shows that a representation de Rham over a finite extension is de Rham over the original local field. Consequently, if the combined weights are distinct at one label, no irreducible constituent can repeat, even on a further finite restriction whenever distinctness persists (in all applications below, distinctness holds at every label).
\item Any one-dimensional subrepresentation, or the determinant of any stable summand, is a de Rham character and therefore arises from an algebraic Hecke character~\cite[Theorem~2.3.13]{Pa}. For a summand of dimension $b$ with algebraic determinant character $\delta$, its determinant in unitary ambient spectra is $\delta|\cdot|^{-bt}$. In particular, finite-quotient twists of Galois representations agree with the corresponding Hecke twists at good places.
\end{itemize}

A character $\alpha$ has \emph{real exponent} $e(\alpha)$ if $|\alpha|=|\cdot|^{e(\alpha)}$; this exponent is invariant under norm pullback. For an algebraic Hecke character it is half-integral, as seen from the sum of the two exponents at a complex place or by restriction to $\mathbb{C}^\times$ at a real place. A line inside~\eqref{eq:r-t-def} (and similarly after cyclic changes) is therefore unitary once shifted back to analytic spectra: its real exponent is half-integral, while every unramified Satake root of a unitary cusp has absolute value strictly between $q_v^{-1/2}$ and $q_v^{1/2}$. The same holds for any line whose good roots occur in a restriction of these spectra, because the residue degree scales both the exponent in the root and $\log q_v$ by the same factor. No such unitarity assumption is made for determinants of higher-dimensional summands.

\subsection{Recovering the local parameter}\label{sec:recover}

At a finite place write $\Sp(h)$ for the $h$-dimensional irreducible representation of the auxiliary $\SL_2$. By the unitary generic classification in the form recorded in~\cite[pp.~5--6 of arXiv:1605.06948]{BH} together with the local Langlands correspondence~\cite{HT,He}, the local parameter of a unitary cusp is a direct sum of blocks
\begin{equation}\label{eq:ug-block}
 U|\cdot|^b\otimes\Sp(h),\qquad
 U\ \text{irreducible unitary},\qquad -\tfrac{1}{2}<b<\tfrac{1}{2},
\end{equation}
with $b\in\mathbb{R}$. The strict inequality constrains the \emph{centres} of the blocks. A single block contributes to the semisimple Weil support the arithmetic progression of twists of $U$ with real exponents
\begin{equation}\label{eq:ug-interval}
 b-\frac{h-1}{2},\ b-\frac{h-1}{2}+1,\ \ldots,\ b+\frac{h-1}{2},
\end{equation}
whose endpoints need not lie in $(-1/2,1/2)$.

\begin{lemma}\label{lem:weil-support}
Within the class of direct sums of blocks~\eqref{eq:ug-block}, the semisimple Weil support determines the full local parameter. This class is closed under direct sums, local restriction, and finite-index local induction.
\end{lemma}

\begin{proof}
For each irreducible summand of the support, its real exponent is intrinsic via the absolute value of its determinant, and removing this exponent determines its unitary part. Group the summands by unitary part $U$ and by real exponent modulo $\mathbb{Z}$. Within each group all intervals~\eqref{eq:ug-interval} lie on a single translate of $\mathbb{Z}$. Intervals of equal length must share the same centre, since their centres differ by an integer of absolute value strictly less than one. For unequal lengths lying on a common $\mathbb{Z}$-translate, the centres differ by $0$ (when the lengths have the same parity) or by $\pm 1/2$ (when the lengths have opposite parity), so in every case the centres differ by at most $1/2$ whereas the half-lengths differ by at least $1/2$; hence the intervals are nested.

If $m(x)$ denotes the recorded multiplicity at a lattice point $x$, then the nonempty level sets
\[
 \{x : m(x) \ge j\},\qquad j=1,2,\ldots,
\]
are precisely these intervals, with multiplicities. This recovers both $b$ and $h$ for every block. The strict inequalities in~\eqref{eq:ug-block} are essential: allowing both endpoints $\pm 1/2$ as centres would make two length-$1$ blocks at $-1/2,1/2$ indistinguishable from a single length-$2$ block centred at $0$.

Restriction preserves unitarity, and a unitary representation induced from a finite-index subgroup is unitary for the orthogonal sum norm on its cosets. Real twists restrict with the same exponent and commute with induction by the projection formula. Decomposing the resulting unitary Weil representations proves the final assertion.
\end{proof}

\begin{proposition}\label{prop:all-finite}
In either transfer problem~\eqref{eq:bc-def} or~\eqref{eq:ind-def}, suppose an isobaric sum of unitary cusps has the prescribed good Euler polynomials and the prescribed infinite parameters in unitary normalization. Suppose further that the prescribed exponent lists, translated by $t$ in~\eqref{eq:unit-norm}, consist of distinct integers at every embedding. Then all finite local parameters match~\eqref{eq:bc-def} or~\eqref{eq:ind-def}, respectively.
\end{proposition}

\begin{proof}
Fix a finite place to be tested and choose a coefficient prime $p$ distinct from its residue characteristic. Both the source and every target constituent admit attachments~\eqref{eq:r-t-def} at $p$. Their good Euler polynomials identify the sum of the target attachments with the restriction or induction, respectively, of the source attachment. In the induction case this follows by evaluating on the cycles of a good Frobenius on the cosets: a cycle of length $f$ contributes $\det(1-X^f A_w)$ for the Frobenius at the corresponding place $w$, and the twists match because $q_w=q_v^f$. Both sides are semisimple by the finite-index assertions of Section~\ref{sec:galois}, using a normal core in the induction case.

On restriction to a decomposition group, Mackey's formula in the induction case gives a sum over the completions above the tested place; passing to Weil groups yields the same cosets because the Weil group is dense in the local absolute Galois group and the subgroups have finite index. Semisimplifying the restriction of a local $p$-adic representation to the Weil group produces the semisimple support of its Weil--Deligne representation: the ascending filtration by the kernels of the powers of the monodromy operator is stable, and the unipotent exponential relating the two actions acts trivially on its graded pieces. Because restriction and finite-index induction are exact, they commute with passing to the Grothendieck group, which suffices for comparing semisimple supports.

Applying~\eqref{eq:weil-support} at the tested place and removing the common twist $|\cdot|^t$ shows that the two local parameters have identical semisimple Weil support. Both belong to the class of Lemma~\ref{lem:weil-support}, giving equality of the full local parameters including monodromy. The argument compares two automorphic or prescribed parameters and needs only semisimple local compatibility; in particular, a decomposition hypothesis such as condition~(H) at one prime need never be transferred to the newly chosen prime $p$.
\end{proof}

\subsection{Analytic tests at one}\label{sec:analytic}

In every finite comparison below, omit the archimedean places together with all finite places above a common sufficiently large finite set of rational primes containing $2$, all auxiliary primes, every ramified place involved, and every exception to a good-polynomial identity in that comparison. Write $L_D^S$ for the resulting partial Euler product over $D$. A \emph{unit at one} is a meromorphic function of order zero at $s=1$; zeros are counted positively and poles negatively.

The standard analytic inputs are the Rankin--Selberg pole theorem, nonvanishing on $\RePart s\ge 1$, and generalized strong multiplicity one~\cite[\S\S4.2--4.4, Theorems~4.2 and~4.3]{Co}. For unitary cusps $\tau,\sigma$ of arbitrary ranks, $L_D^S(s,\tau\times\sigma^\vee)$ is a unit at $s=1$ unless $\tau\simeq\sigma$, in which case it has a simple pole; for isobaric sums it therefore counts isomorphic pairs with multiplicity (including the standard test against the trivial character). To the right of $\RePart s=1$ these partial products are holomorphic and nonzero. Among unitary characters, the partial Hecke $L$-function has a simple pole at $s=1$ precisely for the trivial character.

The rank-four and rank-five arguments in Section~\ref{sec:rank5} also require the following properties of twisted exterior-square $L$-functions.

\begin{lemma}\label{lem:ext-sq}
Let $\tau$ be a unitary cusp of rank four or five, and let $\nu$ be a Hecke character with $e(\nu)\ge 0$. At $s=1$ the partial exterior-square product $L_D^S(s,\tau,\wedge^2\otimes\nu)$ has no zero. It is a unit at $s=1$ if $e(\nu)>0$ or if $\rk(\tau)=5$. In rank four a pole at $s=1$ is simple and forces
\begin{equation}\label{eq:ext-sq-pole}
 e(\nu)=0,\qquad
 \tau^\vee\simeq\tau\otimes\nu,\qquad
 \omega_\tau\nu^2=1,
\end{equation}
where $\omega_\tau$ is the central character of $\tau$.
\end{lemma}

\begin{proof}
Write $\nu=\nu_0|\cdot|^b$ with $\nu_0$ unitary and $b=e(\nu)\ge 0$, translating the variable to $s+b$. For the unitary twist $\nu_0$, both partial square $L$-functions are nonzero on $\RePart s=1$ by Shahidi~\cite[Theorem~1.1]{Sh}. Their product equals $L_D^S(s,\tau\times(\tau\otimes\nu_0))$, so any pole at $s=1$ is simple and forces $\tau^\vee\simeq\tau\otimes\nu_0$. Belt~\cite[Theorems~5.2 and~6.2]{Be} supplies holomorphy in odd rank and the central-character condition in rank four: if $\omega_\tau\nu_0^2=|\cdot|^{iu}$, the only possible pole on $\RePart s=1$ occurs at $1-iu/2$ by the remark following~\cite[Theorem~5.2]{Be}, so a pole at $s=1$ forces $u=0$.

For $\RePart s>1$, the same exterior-square holomorphy together with the symmetric-square holomorphy of Takeda~\cite[Theorem~7.1]{Ta} makes both factors holomorphic; since their Rankin--Selberg product is nonzero there, both factors are units on $\RePart s>1$. Enlarging $S$ at unramified places preserves every stated order at $s=1$, because the product of any two Satake roots of a unitary cusp has absolute value strictly less than $q_v$ by~\eqref{eq:ug-block}.
\end{proof}

All Euler products of formal spectra below begin in a sufficiently far right half-plane. At good places these spectra consist of eigenvalues of known local matrices, sublists of such eigenvalues, their duals, and finitely many tensor operations and character twists, so local bounds guarantee convergence in a right half-plane. Equality of lists means equality with multiplicities and therefore holds for all Frobenius powers; virtual differences correspond to quotients of partial Euler products, and passage to germs at $s=1$ is always carried out via identities with functions whose meromorphic continuation is established.

\section{Realizing orbits of characters}\label{sec:orbits}

Until Section~\ref{sec:real-to-cm}, assume that $F$ and $L$ are both totally real or both CM, so that for every inclusion of intermediate fields every extension of infinite completions has degree one. Fix $p$ and $\iota$ and suppress them from the notation in~\eqref{eq:r-t-def}. For an intermediate field $D$, set $\Gamma_D=\Gal(L/D)$, acting by conjugation on isomorphism classes of representations of $G_L$.

\subsection{Orbits and extensions}\label{sec:orbit-ext}

Two elementary principles govern the Galois decompositions below. First, let $R$ be a representation of $G_D$ whose restriction to $G_L$ is a direct sum of distinct irreducibles. Each summand is an intrinsic isotypic subspace; $G_D$ permutes these subspaces, and the sum over any single $\Gamma_D$-orbit is irreducible over $G_D$ because every submodule is the sum of a stable subset of the distinct summands.

Second, let $D'/D$ be cyclic of prime degree $\ell$ inside $L$. A $\Gamma_D$-orbit either remains transitive under $\Gamma_{D'}$ or splits into $\ell$ orbits permuted transitively by $\Gal(D'/D)$. In the split case, the representation on the orbit sum is induced from the representation on any one smaller orbit sum, since the natural map from the induction is an isomorphism onto the direct sum of translates. In the transitive case, any two extensions of the same irreducible $G_{D'}$-representation to $G_D$ differ by a character of $\Gal(D'/D)$: this quotient acts on the one-dimensional space of $G_{D'}$-intertwiners, and twisting by the corresponding character makes a nonzero intertwiner $G_D$-equivariant.

\subsection{The character construction}\label{sec:char-const}

\begin{proposition}\label{prop:char-orbit}
Suppose $R$ is an irreducible representation of $G_D$ whose restriction to $G_L$ decomposes as
\begin{equation}\label{eq:char-decomp}
 R|_{G_L}=\bigoplus_{i\in I}\xi_i,
\end{equation}
a sum of distinct $p$-adic characters attached to algebraic Hecke characters $\xi_i^{\mathrm{alg}}$ of $L$. Assume that for some real $t$ all $\xi_i^{\mathrm{an}}=\xi_i^{\mathrm{alg}}|\cdot|^{-t}$ are unitary and that the exponents of the $\xi_i^{\mathrm{alg}}$ are distinct at each embedding of $L$. Then there exists a unitary cusp $T$ over $D$ of rank $|I|$ satisfying
\begin{equation}\label{eq:char-realize}
 r^{[t]}(T)\simeq R,\qquad
 \BC_{L/D}(T)=\boxplus_{i\in I}\xi_i^{\mathrm{an}}.
\end{equation}
For any intermediate field $D'$ with $D\subseteq D'\subseteq L$, the restriction $R|_{G_{D'}}$ is realized by the isobaric sum of the analogous cusps for its $\Gamma_{D'}$-orbits.
\end{proposition}

\begin{proof}
Induct on $[L:D]$. When $D=L$ there is a single character, and the claim is class field theory. Otherwise choose a prime cyclic step $D'/D$ inside $L$, and apply the inductive hypothesis to each $\Gamma_{D'}$-orbit in $I$. The resulting cusps over $D'$ are pairwise non-isomorphic because their base changes to $L$ are distinct sums of characters, and conjugation permutes them compatibly with the orbits (by good-polynomial comparison, or by uniqueness of cusps realizing specified representations in~\eqref{eq:r-t-def}).

If there are $\ell=[D':D]$ orbits, cyclically induce one of these cusps from $D'$ to $D$. The resulting unitary cusp $T$ has the required base change to $L$ by Section~\ref{sec:cyclic}. Its infinity exponents translated by $t$ are distinct integers because they may be read after base change to $L$ at any place above the given infinite place; thus~\eqref{eq:r-t-def} applies. By good comparison, $r^{[t]}(T)|_{G_{D'}}$ is the sum of the representations on the smaller orbits, which determines $R$ uniquely over $G_D$ by Section~\ref{sec:orbit-ext}.

If there is a single orbit, the cusp over $D'$ is Galois-invariant and admits a cyclic descent $T_0$ to $D$. Again its base change to $L$ verifies the infinity condition for~\eqref{eq:r-t-def}, and good comparison gives
\[
 r^{[t]}(T_0)|_{G_{D'}}\simeq R|_{G_{D'}}.
\]
Since this common restriction is irreducible, Section~\ref{sec:orbit-ext} furnishes a character of $\Gal(D'/D)$ twisting $T_0$ to a unitary cusp $T$ with $r^{[t]}(T)\simeq R$. This twist is trivial after base change to $D'$ and at infinity, establishing~\eqref{eq:char-realize}. Applying the same result to the orbit sums over any intermediate field $D'$ yields the final claim.
\end{proof}

The final statement of Proposition~\ref{prop:char-orbit} will also be used for fields $D'$ that are non-normal over $D$: it constructs a realization over $D'$ directly from the $G_{D'}$-action in~\eqref{eq:char-decomp}, presupposing no non-normal base change theorem.

\begin{corollary}\label{cor:char-ind}
Let $D\subseteq B\subseteq L$ and let $\xi$ be an algebraic Hecke character of $B$ whose exponents above each embedding of $D$ are distinct. Then $\xi$ admits strong cuspidal automorphic induction to $D$.
\end{corollary}

\begin{proof}
Let $R$ be the induction from $G_B$ to $G_D$ of the $p$-adic character attached to $\xi$. Its restriction to $G_L$ is the sum of the conjugate restrictions, which are distinct because their algebraic Hecke characters have distinct exponents, and the $\Gamma_D$-action is transitive; hence $R$ is irreducible by Section~\ref{sec:orbit-ext}. The conjugate characters share the real exponent $t=e(\xi)$. Proposition~\ref{prop:char-orbit} supplies a unitary cusp realizing $R$, which matches the induction of $\xi|\cdot|^{-t}$ at good places by the Frobenius cycle formula and satisfies~\eqref{eq:ind-def} at infinity by~\eqref{eq:char-realize}. Proposition~\ref{prop:all-finite} then matches every finite place, and restoring the common real twist completes the proof. (For this corollary, distinctness follows directly from the infinity types of the characters themselves without invoking higher-dimensional weight comparison.)
\end{proof}

\subsection{The cusps and their Galois summands over \texorpdfstring{$L$}{L}}\label{sec:top-cusps}

\begin{lemma}\label{lem:top-cusps}
Let $\pi$ be the unitary normalization of a regular algebraic cusp over $D$, and let $\mathcal{C}$ be the list of constituents of $\BC_{L/D}(\pi)$. Then $\mathcal{C}$ is a transitive $\Gamma_D$-set of distinct cusps of a common rank. There is a decomposition
\begin{equation}\label{eq:top-decomp}
 r^{[t]}(\pi)|_{G_L}\simeq\bigoplus_{\theta\in\mathcal{C}}r^{[t]}(\theta)
\end{equation}
in which every irreducible summand on the right occurs with multiplicity one, and conjugation on these summands respects their assignment to $\theta$. Moreover, if $\rk(\theta)>1$, then $r^{[t]}(\theta)$ contains an irreducible summand of dimension greater than one.
\end{lemma}

\begin{proof}
At a prime cyclic step, the children of a cusp form a single orbit by Section~\ref{sec:cyclic}. Lifting the automorphisms of that step to $L$ and inducting on the further changes of each child shows---since base change commutes with conjugation by local restriction and isobaric uniqueness---that $\mathcal{C}$ is a transitive $\Gamma_D$-set of cusps of equal rank. At every embedding the exponent lists of its members are disjoint sublists of the original list, so no cusp repeats. The common shift and good comparison establish~\eqref{eq:top-decomp}, while~\eqref{eq:ht-weights} guarantees distinct labelled Hodge--Tate weights across the entire right-hand side, forcing multiplicity one. Compatibility with conjugation follows from good-polynomial comparison applied to each $\theta$ and its conjugates.

If the final assertion failed for some $\theta$ of rank greater than one, all summands of $r^{[t]}(\theta)$ would be one-dimensional. By Section~\ref{sec:galois} they would furnish unitary Hecke characters in the analytic normalization whose isobaric sum shares the same good Euler polynomials as $\theta$, contradicting isobaric uniqueness for a cusp of rank greater than one.
\end{proof}

This lemma also fixes the indexing of every descent below. Whenever a unitary isobaric sum over an intermediate field $X$ base-changes to a multiplicity-free list $\mathcal{C}$ over $L$ with disjoint infinity exponent lists, the same transitivity argument shows that each cuspidal constituent over $X$ base-changes to a single $\Gamma_X$-orbit in $\mathcal{C}$. Two such orbits cannot overlap and together they exhaust $\mathcal{C}$, so the cuspidal constituents over $X$ correspond bijectively to the $\Gamma_X$-orbits on $\mathcal{C}$. This indexing uses only cyclic transfer and distinctness at infinity.
\section{Descent with one summand of dimension greater than one per cusp}\label{sec:descent}

This section establishes Theorems~\ref{thm:B} and~\ref{thm:C} under the running assumption that infinite completions do not change across $L/F$. A common cyclic descent step is proved first; its analytic input is then verified separately for base change and automorphic induction.

\subsection{Formal products and good comparison}\label{sec:formal-prod}

For a semisimple representation $R$ of $G_X$ under consideration, write $[R]_w$ for the multiset of eigenvalues of $\iota R(\Frob_w)$ multiplied by $|\cdot|_w^{-t}(\Frob_w)$ at a good place $w$. This is a list of complex numbers (no continuity of a transported complex representation is asserted). Write $[R]$ for the family of such lists, suppressing brackets when the use of good spectra is unambiguous; thus $[r^{[t]}(\theta)]_w$ is the list of ordinary Satake roots of the unitary cusp $\theta$. This normalization is compatible with direct sums, restriction, and induction, and duals, tensor operations, and determinants are performed directly on these lists.

For a unitary isobaric sum $T$ over $X$, let $L_X^S(s,[R]\times T^\vee)$ denote the formal Euler product built from the tensor product of the two good lists; it remains a formal product until an identity supplies meromorphic continuation. Say that $Y$ \emph{realizes} $R$ over $X$ if $Y$ is a sum of unitary cusps to which~\eqref{eq:r-t-def} applies termwise and $r^{[t]}(Y)\simeq R$ (the left side denoting the direct sum). Equality at good places suffices, and prescribing the base change of $Y$ to $L$ fixes its infinite components.

\subsection{The descent step}\label{sec:descent-step}

Let $X'/X$ be cyclic of prime degree $\ell$ inside $L$. Let $R$ be a semisimple representation of $G_X$, and suppose $Y'$ realizes $R|_{G_{X'}}$. Assume that $\BC_{L/X'}(Y')$ is a list $\mathcal{C}$ of distinct unitary cusps of common rank $d>1$ satisfying two properties:
\begin{itemize}
\item $\mathcal{C}$ is $\Gamma_X$-stable, and at each embedding of $L$ the combined exponents translated by $t$ are distinct integers;
\item for every $\theta\in\mathcal{C}$, $r^{[t]}(\theta)$ has exactly one irreducible summand $V_\theta$ of dimension greater than one.
\end{itemize}
Good comparison gives the decomposition of $R|_{G_L}$ as in~\eqref{eq:top-decomp} over $\mathcal{C}$. Distinct weights guarantee multiplicity one, and the conjugation action on $V_\theta$ matches the action on $\theta$ because each conjugate is determined by its good polynomials and $V_\theta$ is characterized inside $r^{[t]}(\theta)$ by its dimension.

Let $\mathcal{I}$ be the set of $\Gamma_X$-orbits of the one-dimensional constituents of $R|_{G_L}$. For each $o\in\mathcal{I}$, the sum of the lines in $o$ is a representation of $G_X$ admitting a unitary cuspidal realization $T_o$ by Proposition~\ref{prop:char-orbit} (the common shift and distinct exponents follow from Section~\ref{sec:galois} and~\eqref{eq:ht-weights} over $L$). For any subset $I\subseteq\mathcal{I}$, set $T_I=\boxplus_{o\in I}T_o$.

\begin{lemma}\label{lem:descent}
Suppose there exists a family of subsets $I\subseteq\mathcal{I}$ covering $\mathcal{I}$ such that for each $I$ in the family,
\begin{equation}\label{eq:descent-test}
 L_X^S(s,[R]\times T_I^\vee)
\end{equation}
continues meromorphically to a unit at $s=1$. Then $R$ admits a realization $Y$ over $X$ with $\BC_{X'/X}(Y)=Y'$, having one cuspidal constituent for each $\Gamma_X$-orbit in $\mathcal{C}$. When $\mathcal{I}=\varnothing$ the test~\eqref{eq:descent-test} is vacuous.
\end{lemma}

\begin{proof}
The sum $Y'$ is $\Gal(X'/X)$-invariant because its good polynomials come from restriction of $R$. Its cusps are indexed by the $\Gamma_{X'}$-orbits in $\mathcal{C}$ by Section~\ref{sec:top-cusps}, with conjugation acting compatibly on orbits because base change to $L$ commutes with conjugation.

Fix a $\Gamma_X$-orbit $O$ in $\mathcal{C}$. If $O$ splits into $\ell=[X':X]$ orbits under $\Gamma_{X'}$, cyclically induce any one corresponding cusp of $Y'$ to $X$. If $O$ remains transitive, descend the corresponding invariant cusp of $Y'$ to $X$. Either way, one obtains a unitary cusp whose base change to $X'$ is precisely the part of $Y'$ indexed by $O$, and whose exponents translated by $t$ are distinct integers by comparison over $L$, so~\eqref{eq:r-t-def} applies.

On both the prescribed and constructed sides, the subspace over $O$ given on $G_L$ by $\bigoplus_{\theta\in O}V_\theta$ is stable and irreducible over $G_X$. Their restrictions to $G_{X'}$ agree because both are characterized by their summands on $G_L$. In the split-orbit case both are induced from the same $G_{X'}$-representation; in the transitive case their common restriction to $G_{X'}$ is irreducible. By Section~\ref{sec:orbit-ext}, twisting the descended cusp by a character of $\Gal(X'/X)$---allowed to depend on $O$---identifies these two spaces over $G_X$.

Let $Y$ be the isobaric sum of the resulting cusps over all $O$. Every orbit of summands of dimension greater than one now agrees with the prescribed representation over $G_X$. For each line orbit $o\in\mathcal{I}$, let $T'_o$ be the unitary cusp realizing the corresponding orbit sum inside $r^{[t]}(Y)$ via Proposition~\ref{prop:char-orbit}, and let $\mathcal{J}=\{o\in\mathcal{I} : T'_o\not\simeq T_o\}$. Realizations of distinct orbits cannot be isomorphic, even across the two lists, because their base changes to $L$ are distinct sums of characters.

For every $I$, the actual Rankin--Selberg product $L_X^S(s,Y\times T_I^\vee)$ is a unit at $s=1$: every cusp of $Y$ base-changes to $L$ as a sum of cusps of rank $d>1$, whereas every cusp of $T_I$ base-changes to characters, so an isomorphism over $X$ would contradict isobaric uniqueness over $L$. Cancelling the matched portions at good places yields
\begin{equation}\label{eq:pole-cancel}
 \frac{L_X^S(s,Y\times T_I^\vee)}{L_X^S(s,[R]\times T_I^\vee)}
 = \prod_{o\in\mathcal{J}}
 \frac{L_X^S(s,T'_o\times T_I^\vee)}{L_X^S(s,T_o\times T_I^\vee)}.
\end{equation}
Every numerator on the right is a unit at $s=1$, whereas each denominator has a simple pole if $o\in I$ and is a unit otherwise. Thus the right side has order $|\mathcal{J}\cap I|$ at $s=1$, while the left side has order zero by~\eqref{eq:descent-test}. Since the subsets $I$ cover $\mathcal{I}$, the set $\mathcal{J}$ is empty. Hence $r^{[t]}(Y)\simeq R$ by~\eqref{eq:r-t-def} and good comparison.
\end{proof}

\subsection{The induction on fields}\label{sec:field-ind}

For base change keep the solvable Galois overfield $L$ fixed even when the normal closure $P$ of $E/F$ inside $L$ is strictly smaller. Induct lexicographically on the pair
\begin{equation}\label{eq:lex-ind}
 \bigl([P:F],[E:F]\bigr),
\end{equation}
letting the assertion range over all base fields in $L$ satisfying the hypotheses. The identity extension is trivial. If $F\subsetneq D\subsetneq E$, first base-change to $D$ and then base-change each resulting cusp from $D$ to $E$. For the first step the normal closure lies in $P$ and the degree strictly drops; for the second step the normal closure over $D$ lies in $P$, so its degree over $D$ is at most $[P:D]<[P:F]$. The cusps over $D$ base-change to a partition of $\mathcal{C}=\BC_{L/F}(\pi)$ by further cyclic transfer and uniqueness, so in normalization~\eqref{eq:r-t-def} they inherit condition~(H) with the same $p,\iota$. Local prescriptions compose and Section~\ref{sec:top-cusps} yields the orbit indexing. The identical reduction holds with a rank bound in place of~(H), since ranks do not increase under base change.

It therefore suffices to handle a \emph{primitive} step, meaning $E/F$ has no proper intermediate field. A primitive Galois step is cyclic of prime degree. In the primitive non-normal case set $G=\Gal(P/F)$ and $H=\Gal(P/E)$. Then
\begin{equation}\label{eq:prim-semidirect}
 G=N\rtimes H,\qquad E=P^H,
\end{equation}
where $N$ is elementary abelian and acts regularly on $G/H$. Indeed, the coset action is faithful by definition of $P$ and primitive by maximality of $H$; a minimal nontrivial normal subgroup $N$ of the solvable group $G$ is elementary abelian by minimality applied to its characteristic subgroups; its orbits form a $G$-invariant partition, so faithfulness forces transitivity; and point stabilizers in a transitive abelian group coincide, hence are trivial by faithfulness.

Since $H$ is nontrivial and solvable, it admits a normal subgroup $J\trianglelefteq H$ of prime index. Define
\begin{equation}\label{eq:K-M-def}
 K=P^{N\rtimes J},\qquad M=P^J.
\end{equation}
Both $K/F$ and $M/E$ are cyclic of this prime degree (Figure~\ref{fig:primitive-descent}). One reaches $M$ from $F$ via $K$: the normal closure of $K/F$ lies in $P^N$ (degree $\le |H|<|G|$), and the normal closure of $M/K$ lies in $P$ (degree $\le |N||J|<|G|$). This two-step route avoids applying the inductive hypothesis to $M/F$ directly. Let $Y'$ denote the resulting base change of $\pi$ to $M$; its good Euler polynomials are those of $r^{[t]}(\pi)|_{G_M}$ with the twist removed, and its base change to $L$ is $\mathcal{C}$.

\begin{figure}[t!]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\scriptsize, >=Stealth]
  \definecolor{newdark}{RGB}{18,104,58}
  \definecolor{priorpale}{RGB}{192,232,204}
  \definecolor{softblue}{RGB}{224,236,248}
  \definecolor{navy}{RGB}{24,68,122}
  \definecolor{opengray}{RGB}{236,238,242}
  \definecolor{barred}{RGB}{182,36,36}
  \definecolor{softred}{RGB}{246,216,216}

  \begin{scope}[yshift=6.05cm]
    \node[anchor=west, font=\footnotesize\bfseries] at (0.0, 5.65) {(a) Primitive non-normal reduction $G = N \rtimes H$ (\S\ref{sec:field-ind}--\S\ref{sec:perm-id}): two-step induction route and permutation fields};

    \node[draw=black!75, thick, rounded corners=2pt, fill=white, minimum width=1.25cm, minimum height=0.56cm, font=\footnotesize\bfseries] (F) at (4.45, 0.42) {$F$};
    \node[draw=navy, thick, rounded corners=2pt, fill=softblue, minimum width=2.35cm, minimum height=0.60cm, align=center] (Fl) at (1.45, 2.02) {$F_\lambda = P^{N \rtimes H_\lambda}$\\[-1pt]\tiny base change by~\eqref{eq:lex-ind}};
    \node[draw=newdark, thick, rounded corners=2pt, fill=priorpale!65, minimum width=2.15cm, minimum height=0.60cm, align=center] (K) at (4.45, 2.02) {$K = P^{N \rtimes J}$\\[-1pt]\tiny cyclic prime over $F$};
    \node[draw=black!65, thick, rounded corners=2pt, fill=opengray!70, minimum width=1.45cm, minimum height=0.52cm, align=center] (PN) at (2.95, 3.68) {$P^N$};
    \node[draw=barred, very thick, rounded corners=2pt, fill=white, minimum width=2.05cm, minimum height=0.62cm, align=center] (E) at (8.35, 2.02) {\textbf{$E = P^H$}\\[-1pt]\tiny target non-normal};
    \node[draw=newdark, very thick, rounded corners=2pt, fill=priorpale!85, minimum width=2.35cm, minimum height=0.62cm, align=center] (M) at (8.35, 3.68) {\textbf{$M = P^J$}\\[-1pt]\tiny $Y'$ via $F\!\to\!K\!\to\!M$};
    \node[draw=black!75, thick, rounded corners=2pt, fill=opengray, minimum width=2.45cm, minimum height=0.58cm, align=center] (P) at (5.65, 4.82) {$P \subseteq L$\\[-1pt]\tiny $\Gal(P/F) = N \rtimes H$};

    \draw[newdark, very thick, ->] (F) -- node[pos=0.58, left, xshift=-3pt, align=right, font=\tiny\bfseries, text=newdark] {cyclic\\[-1pt]($H/J$)} (K);
    \draw[newdark, very thick, ->] (K.north east) -- node[pos=0.48, above left, xshift=4pt, yshift=3pt, align=center, font=\tiny\bfseries, text=newdark] {induction\\[-1pt]($<|G|$)} (M.south west);
    \draw[black!60, thick] (F) -- (Fl);
    \draw[black!60, thick] (K) -- (PN);
    \draw[black!60, thick] (Fl) -- (PN);
    \draw[black!60, thick] (PN) -- (P);
    \draw[black!60, thick] (M) -- (P);
    \draw[black!55, thick, dashed] (F) -- node[pos=0.58, below, sloped, yshift=-3pt, font=\tiny, text=black!70] {primitive non-normal} (E);
    \draw[barred, very thick, ->] (M) -- node[right, xshift=3pt, align=left, font=\tiny\bfseries, text=barred] {cyclic descent\\$H/J$ (prime)} (E);

    \node[draw=navy!80, thick, rounded corners=3pt, fill=softblue!45, text width=4.05cm, align=left, inner sep=6pt, font=\fontsize{6.1}{7.2}\selectfont] at (13.15, 2.72) {\raggedright
      \textbf{Permutation identity~\eqref{eq:perm-euler}:}\\[2pt]
      $\displaystyle \mathbb{C}[G/H] \simeq \bigoplus_{[\lambda]\in H\backslash\widehat{N}} \Ind_{N\rtimes H_\lambda}^G \widetilde{\lambda}$\\[4pt]
      yields for any family $W$ over $F$:\\[2pt]
      $\displaystyle L_E^S(s,W_E) = \prod_{[\lambda]} L_{F_\lambda}^S(s, W_{F_\lambda}\otimes\widetilde{\lambda}).$\\[4pt]
      Every $F_\lambda \subseteq P^N$ has strictly smaller closure degree, giving meromorphic continuation of $L_E^S$ at $s=1$ by induction.
    };
  \end{scope}

  \draw[gray!45, thin] (0.0, 5.58) -- (15.32, 5.58);

  \begin{scope}[yshift=0.0cm]
    \node[anchor=west, font=\footnotesize\bfseries] at (0.0, 5.05) {(b) Galois summands over $E$ (by $G_L$-type) and analytic cancellation of $H/J$-twist discrepancies};

    \node[anchor=east, align=right, font=\fontsize{6.4}{7.3}\selectfont\bfseries] at (2.65, 4.05) {Condition~(H)\\(Thms.~\ref{thm:B},~\ref{thm:C})};
    \fill[newdark] (2.90, 3.65) rectangle (5.10, 4.45);
    \node[font=\fontsize{6.3}{7.1}\selectfont\bfseries\boldmath, text=white] at (4.00, 4.05) {$V_\theta$ (aligned)};
    \fill[softred] (5.30, 3.65) rectangle (6.20, 4.45); \draw[barred, thick] (5.30, 3.65) rectangle (6.20, 4.45);
    \node[font=\fontsize{6.0}{6.8}\selectfont\bfseries, text=barred] at (5.75, 4.05) {$x_1\xi_1$};
    \fill[softred] (6.35, 3.65) rectangle (7.25, 4.45); \draw[barred, thick] (6.35, 3.65) rectangle (7.25, 4.45);
    \node[font=\fontsize{6.0}{6.8}\selectfont\bfseries, text=barred] at (6.80, 4.05) {$x_2\xi_2$};
    \node[font=\scriptsize] at (7.55, 4.05) {$\cdots$};
    \draw[navy, very thick, ->] (7.85, 4.05) -- (8.60, 4.05);
    \node[anchor=west, draw=newdark, thick, rounded corners=2pt, fill=priorpale!50, minimum height=0.80cm, text width=6.25cm, align=left, inner sep=5pt, font=\fontsize{6.0}{7.0}\selectfont] at (8.75, 4.05) {
      Pair with $T_I^\vee$ in~\eqref{eq:pole-cancel}: pole order $|\mathcal{J}\cap I| = 0$\\
      $\implies T'_o \simeq T_o$ for every line orbit $o\in\mathcal{I}$.
    };

    \node[anchor=east, align=right, font=\fontsize{6.4}{7.3}\selectfont\bfseries] at (2.65, 2.80) {Rank $4$: $2+2$\\(\S\ref{sec:rank4})};
    \fill[newdark] (2.90, 2.40) rectangle (4.70, 3.20);
    \node[font=\fontsize{6.3}{7.1}\selectfont\bfseries\boldmath, text=white] at (3.80, 2.80) {$A$ ($\dim 2$)};
    \fill[softred] (4.90, 2.40) rectangle (6.70, 3.20); \draw[barred, thick] (4.90, 2.40) rectangle (6.70, 3.20);
    \node[font=\fontsize{6.3}{7.1}\selectfont\bfseries, text=barred] at (5.80, 2.80) {$xB$ ($\dim 2$)};
    \draw[navy, very thick, ->] (7.85, 2.80) -- (8.60, 2.80);
    \node[anchor=west, draw=navy, thick, rounded corners=2pt, fill=softblue!45, minimum height=0.80cm, text width=6.25cm, align=left, inner sep=5pt, font=\fontsize{6.0}{7.0}\selectfont] at (8.75, 2.80) {
      $x^{-1}\wedge^2 Y - \wedge^2 R$ cancels $A\otimes B$~\eqref{eq:rk4-ratio}\\
      $\implies x=1$ or $x=a/b$ (fixed by $Y^\vee\otimes a$).
    };

    \node[anchor=east, align=right, font=\fontsize{6.4}{7.3}\selectfont\bfseries] at (2.65, 1.65) {Rank $5$: $2+3$\\(\S\ref{sec:rank5-cases})};
    \fill[newdark] (2.90, 1.25) rectangle (4.50, 2.05);
    \node[font=\fontsize{6.3}{7.1}\selectfont\bfseries\boldmath, text=white] at (3.70, 1.65) {$A$ ($\dim 2$)};
    \fill[softred] (4.70, 1.25) rectangle (7.45, 2.05); \draw[barred, thick] (4.70, 1.25) rectangle (7.45, 2.05);
    \node[align=center, font=\fontsize{5.9}{6.7}\selectfont\bfseries, text=barred] at (6.075, 1.65) {$xB$ ($\dim 3$)\\$\wedge^2 B = bB^\vee$};
    \draw[navy, very thick, ->] (7.85, 1.65) -- (8.60, 1.65);
    \node[anchor=west, draw=navy, thick, rounded corners=2pt, fill=softblue!45, minimum height=0.80cm, text width=6.25cm, align=left, inner sep=5pt, font=\fontsize{6.0}{7.0}\selectfont] at (8.75, 1.65) {
      $x^{-1}\wedge^2 Y - \wedge^2 R + bx(Y^\vee - R^\vee) = (x^{-1}-1)a$~\eqref{eq:rk5-23}\\
      $\implies L_E^S(s,x^{-1})/\zeta_E^S(s)$ is a unit $\implies x=1$.
    };

    \node[anchor=east, align=right, font=\fontsize{6.4}{7.3}\selectfont\bfseries] at (2.65, 0.50) {Rank $5$: $2+2+1$\\(\S\ref{sec:rank5-cases})};
    \fill[newdark] (2.90, 0.10) rectangle (4.50, 0.90);
    \node[font=\fontsize{6.3}{7.1}\selectfont\bfseries\boldmath, text=white] at (3.70, 0.50) {$A$ ($\dim 2$)};
    \fill[softred] (4.70, 0.10) rectangle (6.30, 0.90); \draw[barred, thick] (4.70, 0.10) rectangle (6.30, 0.90);
    \node[font=\fontsize{6.3}{7.1}\selectfont\bfseries, text=barred] at (5.50, 0.50) {$xB$ ($\dim 2$)};
    \fill[softred] (6.50, 0.10) rectangle (7.45, 0.90); \draw[barred, thick] (6.50, 0.10) rectangle (7.45, 0.90);
    \node[font=\fontsize{6.2}{7.0}\selectfont\bfseries, text=barred] at (6.975, 0.50) {$yc$};
    \draw[navy, very thick, ->] (7.85, 0.50) -- (8.60, 0.50);
    \node[anchor=west, draw=navy, thick, rounded corners=2pt, fill=softblue!45, minimum height=0.80cm, text width=6.25cm, align=left, inner sep=5pt, font=\fontsize{6.0}{7.0}\selectfont] at (8.75, 0.50) {
      \eqref{eq:rk5-221} forces $\{a/x,xb,c^2\}=\{a,b,c^2y^2/x\}$\\
      $\implies a=xb$; $Y^\vee\otimes a$ aligns planes,~\eqref{eq:line-cmp} pins $c$.
    };
  \end{scope}
\end{tikzpicture}%
}
\caption{Proof architecture for non-normal solvable base change in Part~I. \textbf{(a)}~For a primitive non-normal step $E/F$, the Galois group splits as $G=N\rtimes H$, supplying a two-step induction route $F\to K\to M$ of strictly smaller closure degrees and the permutation decomposition~\eqref{eq:perm-euler} over subfields $F_\lambda\subseteq P^N$. \textbf{(b)}~Along the prime cyclic descent $M/E$, green blocks denote aligned Galois summands and red blocks denote unaligned $H/J$-twist discrepancies: condition~(H) is cleared by orbitwise Rankin--Selberg poles (Lemma~\ref{lem:descent}), whereas the three non-(H) partitions $2+2$, $2+3$, and $2+2+1$ in ranks~$4$ and~$5$ are cleared by twisted exterior-square cancellation and duality.}\label{fig:primitive-descent}
\end{figure}

\subsection{A permutation identity}\label{sec:perm-id}

For $\lambda\in\widehat{N}=\Hom(N,\mathbb{C}^\times)$, let $H_\lambda$ denote its stabilizer in $H$, and define
\[
 F_\lambda = P^{N\rtimes H_\lambda},\qquad
 \widetilde{\lambda}(nh)=\lambda(n)\quad (n\in N,\ h\in H_\lambda).
\]
The stabilizer condition makes $\widetilde{\lambda}$ a character, also viewed as a Hecke character of $F_\lambda$. The permutation representation decomposes as
\begin{equation}\label{eq:perm-rep}
 \mathbb{C}[G/H]\simeq
 \bigoplus_{[\lambda]\in H\backslash\widehat{N}}
 \Ind_{N\rtimes H_\lambda}^G \widetilde{\lambda}.
\end{equation}
Indeed, identifying $G/H$ with $N$, the Fourier vector $\sum_{n\in N}\lambda(n)^{-1}[n]$ spans a line on which $N$ acts through $\lambda$ and $H_\lambda$ acts trivially; the sum of the lines in one $H$-orbit affords the indicated induction, and these orbits exhaust a basis.

Let $W$ be a family of good spectra over $F$. At $w\mid v$ in an intermediate field $D$, write $W_D$ for the family obtained by raising the roots at $v$ to the residue degree $f(w/v)$ (a purely formal prescription on good data). Then
\begin{equation}\label{eq:perm-euler}
 L_E^S(s,W_E)
 = \prod_{[\lambda]\in H\backslash\widehat{N}}
 L_{F_\lambda}^S(s,W_{F_\lambda}\otimes\widetilde{\lambda}).
\end{equation}
To verify~\eqref{eq:perm-euler}, tensor~\eqref{eq:perm-rep} with the good matrix of $W$ at $v$ and evaluate on Frobenius. On the left, a cycle of length $f$ contributes trace zero on the $k$-th power unless $f\mid k$, in which case it contributes $f$ times the trace of the $(k/f)$-th power of the matrix at the corresponding place. On the right, the same computation incorporates the product of character values around the cycle, namely $\widetilde{\lambda}$ evaluated on the return Frobenius at that place; equivalently, a cycle of length $f$ with return matrix $B$ yields Euler polynomial $\det(1-X^f B)$.

Every field $F_\lambda$ lies inside $P^N$, so the base change of $\pi$ to $F_\lambda$ is already available by the induction~\eqref{eq:lex-ind}; the trivial-character term lies over $F$ itself. Whenever~\eqref{eq:perm-euler} is applied to an exterior square or tensor product, that functorial operation is formed \emph{before} applying the permutation identity, so each character $\widetilde{\lambda}$ twists the entire exterior square once.

\subsection{Proof of Theorem~\ref{thm:B} for unchanged infinite completions}\label{sec:thmB-proof}

Write $\pi$ in the unitary normalization~\eqref{eq:unit-norm}. If the constituents of $\mathcal{C}=\BC_{L/F}(\pi)$ have rank one, decompose $R=r^{[t]}(\pi)|_{G_E}$ into its $\Gamma_E$-orbit sums of lines on $G_L$; Proposition~\ref{prop:char-orbit} realizes each orbit over $E$, and their sum has the prescribed good polynomials and base change $\mathcal{C}$ to $L$ (hence the prescribed infinite parameters because infinite completions do not change). Proposition~\ref{prop:all-finite} then gives the full strong transfer.

Otherwise apply the primitive non-normal reduction~\eqref{eq:lex-ind}--\eqref{eq:K-M-def}. By Lemma~\ref{lem:top-cusps} and condition~(H), each $\theta\in\mathcal{C}$ has a unique irreducible summand $V_\theta$ of dimension greater than one. Apply Lemma~\ref{lem:descent} with $X=E$, $X'=M$, and $R=r^{[t]}(\pi)|_{G_E}$; it remains to verify~\eqref{eq:descent-test}.

For each $\Gamma_F$-orbit $O$ of lines in $r^{[t]}(\pi)|_{G_L}$ and each intermediate field $D$, let $T_{O,D}$ be the isobaric sum of the orbit cusps of Proposition~\ref{prop:char-orbit} for the $\Gamma_D$-orbits inside $O$. Since every such cusp is built from subspaces of the original representation $r^{[t]}(\pi)$, the family $T_{O,D}$ has the good data prescribed by restriction of $T_{O,F}$. Applying~\eqref{eq:perm-euler} with $W=\pi\times T_{O,F}^\vee$ gives
\begin{equation}\label{eq:thmB-perm}
 L_E^S(s,[R]\times T_{O,E}^\vee)
 = \prod_{[\lambda]\in H\backslash\widehat{N}}
 L_{F_\lambda}^S\bigl(s,\pi_{F_\lambda}\times(T_{O,F_\lambda}^\vee\otimes\widetilde{\lambda})\bigr),
\end{equation}
where $\pi_{F_\lambda}$ is the already constructed base change. The right-hand side is a product of genuine Rankin--Selberg $L$-functions of unitary isobaric sums. Every cusp of $\pi_{F_\lambda}$ base-changes to $L$ as a sum of cusps of rank greater than one, whereas every cusp on the test side base-changes to characters (since $\widetilde{\lambda}$ is trivial over $L$). Hence no pair can be isomorphic, and the product~\eqref{eq:thmB-perm} is a unit at $s=1$.

Taking full $\Gamma_F$-orbits in~\eqref{eq:thmB-perm} is essential because an individual $\Gamma_E$-orbit need not be defined over $F$; the resulting unions cover all $\Gamma_E$-orbits, matching the hypothesis of Lemma~\ref{lem:descent}. Lemma~\ref{lem:descent} supplies the desired realization over $E$ with base change $Y'$ to $M$. At infinity it suffices to compare over $M$, Proposition~\ref{prop:all-finite} supplies every finite local parameter, and restoring the real twist proves Theorem~\ref{thm:B} when infinite completions are unchanged. \qed

\subsection{Proof of Theorem~\ref{thm:C} for unchanged infinite completions}\label{sec:thmC-proof}

Write $\sigma$ for the unitary normalization of the inducing cusp, set $m=\rk(\sigma)$, and take $t$ from~\eqref{eq:unit-norm}. Form
\[
 R = \Ind_{G_E}^{G_F} r^{[t]}(\sigma).
\]
By Mackey's formula, $R|_{G_L}$ is the direct sum over the $[E:F]$ conjugates of $r^{[t]}(\sigma)|_{G_L}$, so $R$ is semisimple. Let $\mathcal{C}$ be the list formed from the corresponding conjugates of $\BC_{L/E}(\sigma)$, indexed by the $F$-embeddings of $E$ into $L$ (even if distinct embeddings share the same image field). Joint regularity ensures disjointness of the combined exponent lists, and~\eqref{eq:ht-weights} gives distinct combined weights. Transitivity on embeddings together with Lemma~\ref{lem:top-cusps} over $E$ makes $\mathcal{C}$ a transitive $\Gamma_F$-set.

If $\mathcal{C}$ consists of characters, Proposition~\ref{prop:char-orbit} directly produces a single unitary cusp over $F$. Otherwise descend along a prime cyclic tower from $L$ to $F$. At each step $X'/X$, the previous step furnishes a realization of $R|_{G_{X'}}$ with base change $\mathcal{C}$ to $L$. Verify~\eqref{eq:descent-test} one $\Gamma_X$-orbit of lines at a time, letting $T$ be its orbit cusp over $X$.

Decompose the finite \'etale algebra
\[
 E\otimes_F X = \prod_i M_i,
\]
indexed by double cosets $G_X\backslash G_F/G_E$. For a representative $g_i$ set $E^{(i)}=g_i E$ and $M_i=XE^{(i)}\subseteq L$, and let $\sigma^{(i)}$ be the transported cusp on $E^{(i)}$. Because $X$ is reached from $F$ by prime cyclic steps, adjoining $E^{(i)}$ at each stage yields a tower from $E^{(i)}$ to $M_i$ with prime cyclic or trivial steps, supplying the isobaric base change $\sigma_{i,M_i}$. Let $T_{M_i}$ be the orbit sum realizing $r^{[t]}(T)|_{G_{M_i}}$ via Proposition~\ref{prop:char-orbit}. Mackey's formula and tensor projection give
\begin{equation}\label{eq:mackey-ind}
 L_X^S(s,[R|_{G_X}]\times T^\vee)
 = \prod_i L_{M_i}^S(s,\sigma_{i,M_i}\times T_{M_i}^\vee).
\end{equation}
Explicitly, $R|_{G_X}$ is the sum of the inductions from $G_{M_i}$ of the transported restrictions, tensoring with $T^\vee$ restricts the test to $G_{M_i}$ inside each induction, and the Frobenius cycle calculation of Section~\ref{sec:perm-id} establishes~\eqref{eq:mackey-ind}. Comparing ranks over $L$ again excludes any pole, so~\eqref{eq:mackey-ind} is a unit at $s=1$.

Lemma~\ref{lem:descent} descends the realization from $X'$ to $X$. Iterating down to $F$ yields a single cusp because $\mathcal{C}$ is $\Gamma_F$-transitive. Its infinite parameters satisfy~\eqref{eq:ind-def} by comparison over $L$, Proposition~\ref{prop:all-finite} matches all finite places, and restoring the real norm power completes the proof of Theorem~\ref{thm:C} when infinite completions are unchanged. \qed

\section{Base change through rank five}\label{sec:rank5}

\subsection{Reduction to three partitions}\label{sec:three-part}

Continue assuming until Section~\ref{sec:real-to-cm} that infinite completions remain unchanged across $L/F$. Theorem~\ref{thm:B} already proves Theorem~\ref{thm:A} for $n\le 3$. If $n\le 5$ and $\BC_{L/F}(\pi)$ is non-cuspidal, then its constituents have common rank at most two by Lemma~\ref{lem:top-cusps}, so Theorem~\ref{thm:B} applies again.

Assume therefore that $\BC_{L/F}(\pi)$ is cuspidal. Any isobaric base change to an intermediate field matching the good polynomials must itself be cuspidal, since changing it further to $L$ along a prime cyclic tower recovers $\BC_{L/F}(\pi)$ by uniqueness and no isobaric summand vanishes under cyclic base change. In particular, every base change already constructed in the induction~\eqref{eq:lex-ind} is cuspidal.

Apply the primitive non-normal reduction of Section~\ref{sec:field-ind}, with $G=N\rtimes H$ and $K,M,J$ as in~\eqref{eq:prim-semidirect}--\eqref{eq:K-M-def}. The base change $Y'$ to $M$ is a cusp, invariant over $E$ by its good polynomials; let $Y$ be a unitary cyclic descent of $Y'$ to $E$. Its exponents translated by $t$ are distinct integers. Set
\[
 R = r^{[t]}(\pi)|_{G_E},\qquad R_Y = r^{[t]}(Y).
\]
These representations agree on $G_M$, and their common restriction to $G_L$ is multiplicity-free; both statements are unaffected by twisting $Y$ by any character of $\Gal(M/E)=H/J$. Any irreducible summand of the common $G_L$-restriction that is stable on both sides over $G_E$ extends to $G_E$ on the two sides with a discrepancy character factoring through $H/J$ (since the summands are intrinsic by multiplicity one, the actions agree on $G_M$, and Schur's lemma applies on that summand). One such summand can therefore be aligned by twisting $Y$. Moreover, every character of $H/J$ extends to $G=N\rtimes H$ via the projection $G\to H$, hence is the restriction to $E$ of a finite-order Hecke character over $F$.

If $R|_{G_L}$ has at most one irreducible summand of dimension greater than one, Theorem~\ref{thm:B} applies. The only remaining dimension partitions are
\begin{equation}\label{eq:three-part}
 2+2,\qquad 2+3,\qquad 2+2+1.
\end{equation}
Below, write simply $R$ for the good spectrum $[R]$; capital letters without a subscript $p$ denote lists of Satake roots in analytic normalization. Addition of lists denotes disjoint union with multiplicities, multiplication denotes tensor product, characters scale every root, and differences represent quotients of partial Euler products as in Section~\ref{sec:analytic}.

In each case one seeks a unitary cusp over $E$ with good spectrum $R$. Once found, its cyclic base change to $M$ equals $Y'$ by uniqueness, so it automatically has the prescribed infinite parameters even if obtained via duality or twisting. Proposition~\ref{prop:all-finite} then establishes strong base change after restoring the real shift, without needing a Galois attachment for a corrected cusp before regularity is known.

\subsection{Rank four}\label{sec:rank4}

Let $A_p,B_p$ be the two irreducible planes on $G_L$. Their isomorphism classes are permuted by $G_F$. If $G_F$ exchanged them, the kernel of the permutation would cut out a quadratic extension of $F$ in $L$, and the operator acting as $1$ on $A_p$ and $-1$ on $B_p$ would intertwine $r^{[t]}(\pi)$ with its twist by that quadratic character; good comparison would give a quadratic self-twist of $\pi$, contradicting cuspidality of $\BC_{L/F}(\pi)$. Thus both planes descend to actual subrepresentations over $G_F$, denoted by the same symbols.

Let $\alpha,\beta$ be their determinant characters over $F$ in analytic normalization, and set $a=\alpha_E$, $b=\beta_E$, so $\alpha\beta=\omega_\pi$ by good comparison. Order the planes so that
\[
 e(\alpha)\le 0,\qquad e(\beta)=-e(\alpha).
\]
Both planes are likewise stable on the descent side over $G_E$ because the actions on the isomorphism classes of $G_L$-summands coincide. Aligning the first plane by a cyclic twist of $Y$ puts the good spectra over $E$ in the form
\begin{equation}\label{eq:rk4-spec}
 R=A+B,\qquad Y=A+xB,
\end{equation}
where $x$ factors through $H/J$, $\det A=a$, and $\det B=b$.

\begin{lemma}\label{lem:rk4-U}
The formal product $U(s)=L_E^S(s,\wedge^2 R\otimes a^{-1})$ continues meromorphically to $s=1$ with at most a simple pole; a pole occurs only if $\alpha=\beta$ over $F$.
\end{lemma}

\begin{proof}
By the permutation identity~\eqref{eq:perm-euler},
\begin{equation}\label{eq:rk4-U-prod}
 U(s) = \prod_{[\lambda]\in H\backslash\widehat{N}}
 L_{F_\lambda}^S\bigl(s,\pi_{F_\lambda},\wedge^2\otimes\alpha_{F_\lambda}^{-1}\widetilde{\lambda}\bigr).
\end{equation}
Every $\pi_{F_\lambda}$ is a unitary cusp of rank four, and every twist has nonnegative real exponent. By Lemma~\ref{lem:ext-sq}, a pole of a factor forces $e(\alpha)=0$ and
\begin{equation}\label{eq:rk4-dual}
 \pi_{F_\lambda}^\vee \simeq \pi_{F_\lambda}\otimes\alpha_{F_\lambda}^{-1}\widetilde{\lambda}.
\end{equation}
Over $G_{F_\lambda}$, the Galois character $\det A_p$ corresponds to $\alpha|\cdot|^{2t}$. Multiplying good spectra in~\eqref{eq:rk4-dual} by $|\cdot|^{-t}$ gives, by semisimple comparison,
\begin{equation}\label{eq:rk4-gal-dual}
 (A_p\oplus B_p)^\vee \simeq (A_p\oplus B_p)\otimes(\det A_p)^{-1}\widetilde{\lambda}
\end{equation}
on $G_{F_\lambda}$ (note the essential factor of $2$ in the determinant shift).

On $G_L$, the character $\widetilde{\lambda}$ is trivial and $A_p^\vee\simeq A_p\otimes(\det A_p)^{-1}$. Matching $A_p^\vee$ with the second summand on the right of~\eqref{eq:rk4-gal-dual} would identify $A_p$ with $B_p$ on $G_L$, contradicting distinctness of labelled weights. Therefore~\eqref{eq:rk4-gal-dual} yields $A_p^\vee\simeq A_p^\vee\otimes\widetilde{\lambda}$ over $G_{F_\lambda}$. Any intertwiner is scalar on $G_L$ by irreducibility there, forcing $\widetilde{\lambda}=1$ and hence $\lambda=1$.

The sole factor in~\eqref{eq:rk4-U-prod} capable of having a pole is therefore the $F$-factor twisted by $\alpha^{-1}$. Its pole is at most simple, and~\eqref{eq:ext-sq-pole} gives $1=\omega_\pi\alpha^{-2}=\beta/\alpha$. Only triviality of the finite character $\widetilde{\lambda}$ on $G_L$ was used; no such assumption was made on $\beta/\alpha$.
\end{proof}

Expanding the exterior squares of~\eqref{eq:rk4-spec} cancels the mixed terms $A\otimes B$ after twisting $\wedge^2 Y$ by $x^{-1}$, producing
\begin{equation}\label{eq:rk4-ratio}
 \frac{L_E^S(s,Y,\wedge^2\otimes x^{-1}a^{-1})}{U(s)}
 = \frac{L_E^S(s,x^{-1})\,L_E^S(s,xb/a)}{\zeta_E^S(s)\,L_E^S(s,b/a)}.
\end{equation}
By Lemma~\ref{lem:ext-sq}, the numerator on the left of~\eqref{eq:rk4-ratio} has no zero at $s=1$. If $x\neq 1$ and $xb/a\neq 1$, then the right side has order $1+\mathbf{1}_{a=b}$ at $s=1$ (since $e(b/a)\ge 0$ and $\alpha=\beta$ implies $a=b$), whereas Lemma~\ref{lem:rk4-U} bounds the order of the left side by at most $\mathbf{1}_{a=b}$, a contradiction.

If $x=1$ the descent $Y$ already works. Otherwise $x=a/b$, which forces both $a$ and $b$ to be unitary. Then $Y^\vee\otimes a$ is a unitary cusp with good spectrum
\[
 aA^\vee + (a/x)B^\vee = A + B = R,
\]
completing the rank-four case by the remark at the end of Section~\ref{sec:three-part}.

\subsection{Rank five}\label{sec:rank5-cases}

First isolate the analytic consequence of the induction hypothesis in rank five. Call a Hecke character on $E$ an \emph{allowed twist} if it is the restriction to $E$ of a Hecke character on $F$ of nonnegative real exponent (in particular, any character of $H/J$ is allowed). The standard and exterior-square partial $L$-functions of $R$ and $R^\vee$ twisted by any allowed character are units at $s=1$: applying~\eqref{eq:perm-euler} with the twist over $F$, every $\pi_{F_\lambda}$ is a unitary cusp of rank five, so Section~\ref{sec:analytic} and the odd-rank case of Lemma~\ref{lem:ext-sq} apply to every factor. The same unit property holds for any actual unitary cusp $Y$ of rank five and its dual.

One elementary comparison will be invoked twice: if the good spectra of a unitary cusp $Y_1$ and $R$ differ solely by replacing a unitary line $c$ from $F$ by a unitary line $c'$, twisting both standard products by $c^{-1}$ gives the ratio
\begin{equation}\label{eq:line-cmp}
 \frac{L_E^S(s,c'/c)}{\zeta_E^S(s)},
\end{equation}
which is a unit at $s=1$ only when $c'=c$.

\subsubsection*{Case 1: A plane and a triple ($2+3$).}
Dimension distinguishes the two summands over $L$, so both are stable over $G_F$. Denote their good spectra over $E$ by $A,B$ and their determinants by $a,b$ (both coming from $F$). Align the plane so that $R=A+B$ and $Y=A+xB$ with $x$ factoring through $H/J$. Dualizing all lists simultaneously if necessary, assume $e(a)\le 0$, so $e(b)=-e(a)$.

Since $\wedge^2 B = bB^\vee$ for a rank-three spectrum, the virtual identity
\begin{equation}\label{eq:rk5-23}
 x^{-1}\wedge^2 Y - \wedge^2 R + bx(Y^\vee - R^\vee) = (x^{-1}-1)a
\end{equation}
holds: the exterior difference cancels $A\otimes B$, and the residual term $(x-1)bB^\vee$ cancels against $bx(x^{-1}-1)B^\vee$. Twisting~\eqref{eq:rk5-23} by $a^{-1}$, both $a^{-1}$ and $b/a$ are allowed twists, so the left-hand side produces a unit at $s=1$. The right-hand side yields $L_E^S(s,x^{-1})/\zeta_E^S(s)$, forcing $x=1$. Reversing the duality if used gives the required match.

\subsubsection*{Case 2: Two planes exchanged over the base and one line ($2+2+1$, exchanged).}
The line is stable over $G_F$ and yields a unitary character $c$ over $E$ by Section~\ref{sec:galois}. If $G_F$ exchanges the two plane labels over $L$, then $G_E$ still exchanges them: otherwise $E$ would contain the quadratic field cut out by the permutation, contradicting primitivity and non-normality of $E/F$. Hence the sum of the two planes is irreducible over $G_E$.

If that four-dimensional sum stays irreducible over $G_M$, align it by a single cyclic twist of $Y$. If it splits over $G_M$, then the prime quotient $H/J$ necessarily has order two and exchanges the two planes; both $G_E$-extensions are induced from the same plane on $G_M$ by Section~\ref{sec:orbit-ext}, so they already agree. In either subcase only the line can differ, and~\eqref{eq:line-cmp} forces agreement.

\subsubsection*{Case 3: Two planes defined over the base and one line ($2+2+1$, stable).}
After aligning the first plane, the good spectra take the form
\begin{equation}\label{eq:rk5-spec}
 R = A+B+c,\qquad Y = A+xB+yc,\qquad a=\det A,\quad b=\det B,
\end{equation}
where $a,b,c$ come from $F$, $c$ is unitary, and $x,y$ factor through $H/J$. If $x=1$,~\eqref{eq:line-cmp} finishes the proof. Assume $x\neq 1$; since $H/J$ has prime order, $x$ generates its character group, so $y=x^k$ for a unique integer $0\le k<[M:E]$.

Define in the Laurent polynomial ring $\mathbb{Z}[T,T^{-1}]$
\[
 U(T) = \frac{T^{k-1}-1}{T^{-1}-1},\qquad V(T) = \frac{T^k-1}{T-1}.
\]
Both quotients are exact in $\mathbb{Z}[T,T^{-1}]$ and are evaluated at $T=x$ only after division. The following virtual identity holds:
\begin{equation}\label{eq:rk5-221}
 x^{-1}\wedge^2 Y - \wedge^2 R - cU(x)(x^{-1}Y-R) - cV(x)(Y-R)
 = (x^{-1}-1)a + (x-1)b + (1-y^2/x)c^2.
\end{equation}
Indeed, substituting~\eqref{eq:rk5-spec} into $x^{-1}\wedge^2 Y - \wedge^2 R$ cancels $A\otimes B$ and leaves mixed line terms $(y/x-1)cA + (y-1)cB$. Since $x^{-1}Y-R$ has $A$-coefficient $x^{-1}-1$ (and no $B$-term) while $Y-R$ has $B$-coefficient $x-1$ (and no $A$-term), the two subtractions remove these mixed terms identically. The remaining coefficient of $c^2$ follows from the Laurent identity
\[
 \frac{(T^{k-1}-1)^2}{T^{-1}-1} + \frac{(T^k-1)^2}{T-1}
 = \frac{(T^k-1)^2 - T(T^{k-1}-1)^2}{T-1}
 = T^{2k-1}-1,
\]
confirming~\eqref{eq:rk5-221} for all $k\ge 0$ (including $k=0,1$).

Under any allowed twist, expanding $U(x)$ and $V(x)$ shows that the left side of~\eqref{eq:rk5-221} yields a unit at $s=1$, since $c$ and all powers of $x$ are unitary and come from $F$. Now exploit the right side in two steps.

First, $e(a)+e(b)=0$ because $abc$ and $c$ are unitary. If $e(a)<0$, twisting~\eqref{eq:rk5-221} by $a^{-1}$ gives a contribution $L_E^S(s,x^{-1})/\zeta_E^S(s)$ of order $1$ at $s=1$ from $(x^{-1}-1)a$, while every term involving $b$ or $c^2$ has strictly positive real exponent and contributes a unit---contradicting order zero. The symmetric argument with $b^{-1}$ rules out $e(b)<0$. Hence both $a$ and $b$ are unitary.

Second, twist~\eqref{eq:rk5-221} by the inverse of each distinct character appearing on the right; each twist is now allowed. Comparing pole orders of Hecke $L$-functions counts multiplicities and yields the multiset equality
\begin{equation}\label{eq:rk5-multiset}
 \{a/x,\, xb,\, c^2\} = \{a,\, b,\, c^2 y^2/x\}.
\end{equation}
Because $x\neq 1$, $a/x\neq a$ and $xb\neq b$. If $a\neq xb$, then neither $a/x$ nor $xb$ could match $a$ or $b$ on the right, forcing both to occupy the single remaining slot $c^2y^2/x$, which is impossible even if $a/x=xb$. Thus $a=xb$.

The unitary cusp $Y^\vee\otimes a$ now carries precisely the two desired planes $A+B$, with line $a/(cy)$. (Equation~\eqref{eq:rk5-multiset} alone yields only $y^2=x$ after the exchange.) Applying the standard comparison~\eqref{eq:line-cmp} to $Y^\vee\otimes a$ forces $a/(cy)=c$, identifying the line itself. This completes all three cases of~\eqref{eq:three-part} and establishes Theorem~\ref{thm:A} whenever infinite completions do not change. \qed

\subsection{From totally real to CM fields}\label{sec:real-to-cm}

It remains to treat the case where $F$ is totally real and $L$ is CM. One unified argument handles Theorems~\ref{thm:A},~\ref{thm:B}, and~\ref{thm:C} simultaneously while preserving condition~(H) over $L$ itself (passing first to the maximal totally real subfield of $L$ could merge orbits of lines into higher-dimensional irreducible summands).

Set $D=E$ in the base change problem and $D=F$ in the induction problem, and let $\Phi$ denote the prescribed parameters on $D$ in unitary normalization. Their restriction to $L$ is realized by an isobaric list $\mathcal{C}$ of cusps---namely $\BC_{L/F}(\pi)$ for base change, and the conjugate changes of $\sigma$ from Section~\ref{sec:thmC-proof} for induction (by the local Mackey formula). Disjointness of exponent lists persists by Lemma~\ref{lem:inf-temp} and joint regularity in Theorem~\ref{thm:C}. Let $\mathcal{O}$ be the set of $\Gamma_D$-orbits on $\mathcal{C}$ (a singleton for induction).

\subsubsection*{Auxiliary quadratic fields.}
Choose three quadratic CM extensions $C_1,C_2,C_3$ of $F$ together with distinct odd finite places $v_1,v_2,v_3$ of $F$ such that:
\begin{itemize}
\item each $v_i$ is ramified in $C_i$ and unramified in $L$ and in every $C_j$ ($j\neq i$);
\item all input cusps, all members of $\mathcal{C}$, and (when used) the fixed Galois representations in condition~(H) are unramified above each $v_i$, with $v_i\nmid p$.
\end{itemize}
One may additionally require the $C_i$ to split at any prescribed finite set of places disjoint from $\{v_1,v_2,v_3\}$: choose the $v_i$ first and prescribe local square classes of defining elements (including negative signs at every real place) by weak approximation. The same construction applies with $C_1,C_2$ held fixed, selecting $v_3$ unramified in $C_1$ and $C_2$.

The three extensions are linearly disjoint even over $L$, because at a place above $v_i$ any product of quadratic characters involving the $i$-th character stays ramified. Write $B_i=BC_i$, $B_{ij}=BC_iC_j$, and $B_{123}=BC_1C_2C_3$ for composita with any subfield $B\subseteq L$; every field carrying at least one index is CM by the complex-conjugation argument of Section~\ref{sec:fields}.

Base-change the input to the compositum of its base field with $C_i$ via prime cyclic transfer. It remains cuspidal because a quadratic self-twist ramified at a spherical place is impossible; the same applies to each cusp of $\mathcal{C}$ over $L_i/L$ and successively upon adjoining the other auxiliary fields. Distinctness persists via infinite parameters, and for induction the embeddings above a fixed embedding of $C_i$ coincide with the embeddings of $E$ above the underlying embedding of $F$ by linear disjointness, preserving joint regularity.

When condition~(H) is invoked, it persists over $L_i$ because the relevant Galois \emph{images} do not change: inertia at a place of $L$ over $v_i$ lies in the kernel of the chosen representation of a constituent on $L$ and surjects onto $\Gal(L_i/L)$, so every element of $G_L$ can be multiplied by an element of that kernel to enter $G_{L_i}$. Only a single coefficient prime $p,\iota$ is used.

\subsubsection*{Realizations over the auxiliary fields.}
Applying the already proved CM cases to $C_i\subseteq E_i\subseteq L_i$ produces an isobaric sum $Y_i$ over $D_i$ whose local parameters equal the restriction of $\Phi$ (in the induction case, by the local Mackey identity for the disjoint compositum $E\otimes_F C_i=E_i$). Under the natural isomorphism $\Gal(L_i/D_i)\simeq\Gal(L/D)$, the cusps of $Y_i$ are indexed by $\mathcal{O}$. The sum $Y_i$ is invariant over $D$ by its parameters, and each constituent is individually invariant: the involution of $D_i/D$ extends to $L_i$ fixing $L$, hence fixes every changed cusp from $\mathcal{C}$ and fixes the orbit indexing each constituent.

For $i\neq j$, the base changes of $Y_i$ and $Y_j$ to $D_{ij}$ coincide by their local parameters, and each labelled cusp stays cuspidal there: $D_{ij}/D_i$ is ramified above $v_j$, whereas $\Phi$ restricted to $D_i$ is unramified above $v_j$ (by unramified restriction in~\eqref{eq:bc-def} and unramified local induction in~\eqref{eq:ind-def}), ruling out a quadratic self-twist. The same holds at the third quadratic step, and comparison over $L_{ij}$ shows that the common cusps over $D_{ij}$ agree label by label.

\subsubsection*{A common descent.}
Fix $O\in\mathcal{O}$ and let $\mathcal{D}_i$ be the two-element set of cyclic descents to $D$ of the cusp of $Y_i$ indexed by $O$, differing by the quadratic character $\eta_i$ of $D_i/D$. No nonempty product of distinct $\eta_i$ stabilizes any such descent, since base change to the corresponding quadratic subfield of $D_{123}$ would then split it, whereas its base change to $D_{123}$ is cuspidal.

Given $\rho_i\in\mathcal{D}_i$ and $\rho_j\in\mathcal{D}_j$, their base changes to $D_{ij}$ coincide. Comparing first over $D_i$ by the cyclic fibre theorem for $D_{ij}/D_i$ (whose character is $\eta_j|_{D_i}$) and then over $D$ via $D_i/D$ gives
\begin{equation}\label{eq:quad-descent}
 \rho_j \simeq \rho_i\otimes\eta_i^a\eta_j^b,\qquad a,b\in\{0,1\},
\end{equation}
all intermediate base changes being cuspidal because their further change to $D_{ij}$ is cuspidal. Equation~\eqref{eq:quad-descent} shows that $\mathcal{D}_i\cap\mathcal{D}_j$ is nonempty, and absence of product self-twists makes it a singleton.

Let $\rho$ be the unique element of $\mathcal{D}_1\cap\mathcal{D}_2$. The intersections of $\mathcal{D}_3$ with $\mathcal{D}_1$ and $\mathcal{D}_2$ are $\rho\otimes\eta_1^a$ and $\rho\otimes\eta_2^b$, which as elements of $\mathcal{D}_3$ differ by $\eta_3^c$. Thus $\eta_1^a\eta_2^b\eta_3^c$ stabilizes $\rho$, forcing $a=b=c=0$. Hence $\rho\in\mathcal{D}_1\cap\mathcal{D}_2\cap\mathcal{D}_3$ is a single common descent, already determined by $C_1,C_2$ alone.

\subsubsection*{Local identification.}
Form the isobaric sum over $O\in\mathcal{O}$ of these common descents. To verify any finite place of $D$, keep $C_1,C_2$ fixed and choose a new third field $C_3$ split at the place of $F$ below it. The argument above places the same descent inside the new $\mathcal{D}_3$, and at a split place local cyclic base change leaves the parameter unchanged, yielding $\Phi$ exactly (including at places ramified in $C_1$ or $C_2$).

At a complex place of $D$ the same conclusion is immediate. At a real place of $D$ the restriction to $W_{\mathbb{C}}$ is prescribed: each conjugate pair of distinct complex characters determines a unique induced two-dimensional representation of $W_{\mathbb{R}}$, and by Lemma~\ref{lem:inf-temp} and regularity of the entire list, at most one conjugation-fixed complex character remains. Its two extensions to $W_{\mathbb{R}}$ differ by the real sign character, so the determinant of the full list fixes the choice.

For base change, the prescribed determinant is the norm pullback of the original central character; the central character of the descended sum agrees with it at every finite place, hence everywhere by character uniqueness, pinning the sign. For nontrivial induction ($[E:F]>1$), no real one-dimensional summand can occur: if $E$ is CM, every real contribution is induced from $\mathbb{C}^\times$, so a conjugation-fixed complex character would repeat on restriction, violating joint regularity; if $E$ is totally real, odd inducing rank is excluded by the shared central exponent, and at even rank Lemma~\ref{lem:inf-temp} and parity leave no real line. (The identity induction $E=F$ is trivial.)

Thus~\eqref{eq:bc-def} and~\eqref{eq:ind-def} hold at every place, with one cusp per orbit (a single cusp for induction). For base change the orbit bijection over the original $L$ follows by base-changing the constructed sum to $L$ and applying Section~\ref{sec:top-cusps}. Restoring the real twist in~\eqref{eq:unit-norm} completes the proofs of Theorems~\ref{thm:A},~\ref{thm:B}, and~\ref{thm:C} (the rank-one case $m=1$ of Theorem~\ref{thm:C} in particular includes the totally-real-to-CM case of Corollary~\ref{cor:char-ind}). \qed
\section{Determination of every local parameter from a weak match}\label{sec:local}

The notation of Sections~\ref{sec:intro}--\ref{sec:rank5} remains in force. The only transfer result from Part~I invoked in the proof of Theorem~\ref{thm:D} is the automorphic induction of regular characters in Corollary~\ref{cor:char-ind}; in particular, the representations compared below may have repeated infinitesimal exponents.

\begin{maintheorem}\label{thm:D}
The following assertions hold in all ranks, with every automorphic representation taken to be an isobaric sum of unitary cuspidal representations of general linear groups.
\begin{enumerate}
\item Let $B$ be a totally real or CM number field, and let $\rho$ be a continuous finite-image complex representation of $G_B$. If an automorphic representation $\Sigma$ over $B$ agrees with $\rho$ in its unramified Euler polynomials outside a finite set of places, then $\phi_v(\Sigma)$ is the local Langlands parameter of $\rho$ at every place $v$.
\item Let $F\subseteq E\subseteq L$ be as in Section~\ref{sec:fields} (so $L/F$ is finite solvable Galois and each of $F,L$ is totally real or CM). If $\Pi$ over $E$ weakly matches the base change of $\pi$ over $F$, then $\Pi$ satisfies~\eqref{eq:bc-def} at every place. If $\Pi$ over $F$ weakly matches the automorphic induction of $\pi$ over $E$, then $\Pi$ satisfies~\eqref{eq:ind-def} at every place.
\end{enumerate}
\end{maintheorem}

In part~(1), the image of $\rho$ need not be solvable; the field $B$ is assumed totally real or CM so that Lemma~\ref{lem:global-field} and Corollary~\ref{cor:char-ind} supply auxiliary testing cusps via solvable CM overfields. Moreover, if a candidate isobaric match is given as a sum of cusps with individual real norm shifts, those shifts automatically vanish in~(1): at good places every constituent has Satake roots of absolute value one, forcing its central character to have real exponent zero. In part~(2), a common real norm twist may be restored freely. Both parts assume the existence of the weak match and recover the full local Langlands parameter, including the monodromy operator at every finite place.

In rank two, Martin and Ramakrishnan~\cite[Proposition~1.5]{MR} proved the passage from almost-everywhere agreement to full local correspondence in the Artin problem. As Martin~\cite[p.~10]{Ma} observed, characterization solely via twists by characters of the original local field encounters an obstruction in higher rank. Varying both the local field extension and the twisting character---and globally inducing the testing character back to the base field---overcomes this obstruction without requiring any new base change of the representation being tested.

\subsection{The local information carried by the tests}\label{sec:local-info}

Normalize reciprocity as in Section~\ref{sec:cyclic}. For a non-archimedean local field $K$, write $I_K$ for inertia, $\Phi_K$ for a geometric Frobenius lift, and $q_K$ for the residue cardinality. For a Frobenius-semisimple Weil--Deligne parameter $R$, let $D(R)$ denote the representation of $W_K$ on the kernel of its monodromy operator. Then
\[
 L_K(s,R)^{-1} = \det\bigl(1 - q_K^{-s}\Phi_K \mid D(R)^{I_K}\bigr).
\]
In the $W_K\times\SL_2(\mathbb{C})$ description of~\eqref{eq:ug-block}, a block $U|\cdot|^b\otimes\Sp(h)$ contributes the single highest-weight line on $\SL_2$, namely
\begin{equation}\label{eq:kernel-ep}
 U|\cdot|^{b+(h-1)/2},
\end{equation}
to $D(R)$: the full arithmetic progression~\eqref{eq:ug-interval} collapses to its right endpoint (Figure~\ref{fig:local-monodromy}).

Unitarity yields an additional symmetry: in~\eqref{eq:ug-block}, blocks with centres $b$ and $-b$ and the same $(U,h)$ occur with equal multiplicity (from the complementary-series description~\cite{BH} or equality with the conjugate contragredient). Call such a sum \emph{paired} (with $-1/2<b<1/2$ understood). Direct sums, restriction, and finite-index induction preserve pairing by the argument of Lemma~\ref{lem:weil-support}, as does tensoring with a unitary Weil representation carrying trivial monodromy; finite-image parameters are likewise paired.

\begin{figure}[t!]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\scriptsize, >=Stealth]
  \definecolor{newdark}{RGB}{18,104,58}
  \definecolor{priorpale}{RGB}{192,232,204}
  \definecolor{softblue}{RGB}{224,236,248}
  \definecolor{navy}{RGB}{24,68,122}
  \definecolor{barred}{RGB}{182,36,36}
  \definecolor{softred}{RGB}{246,216,216}
  \definecolor{opengray}{RGB}{236,238,242}

  \begin{scope}[yshift=5.85cm]
    \node[anchor=west, font=\footnotesize\bfseries] at (0.0, 3.72) {(a) Full semisimple Weil support (Lemma~\ref{lem:weil-support}): progressions on distinct $\mathbb{Z}$-translates};

    \fill[priorpale!55] (6.1, 0.72) rectangle (8.9, 2.72);
    \draw[newdark!75, dashed, thick] (6.1, 0.72) -- (6.1, 2.72);
    \draw[newdark!75, dashed, thick] (8.9, 0.72) -- (8.9, 2.72);
    \node[anchor=south, fill=white, inner sep=2pt, font=\fontsize{6.0}{6.8}\selectfont\bfseries, text=newdark] at (7.5, 2.82) {strict centre band $(-1/2,\,1/2)$};

    \draw[->, thick] (1.1, 0.72) -- (14.2, 0.72);
    \foreach \v/\lbl in {-2.0/$-2$, -1.5/$-\tfrac{3}{2}$, -1.0/$-1$, -0.5/$-\tfrac{1}{2}$, 0.0/$0$, 0.5/$\tfrac{1}{2}$, 1.0/$1$, 1.5/$\tfrac{3}{2}$, 2.0/$2$} {
      \pgfmathsetmacro{\xp}{7.5 + 2.8*\v}
      \draw[thick] (\xp, 0.72) -- (\xp, 0.58);
      \node[anchor=north, font=\fontsize{6.1}{6.8}\selectfont] at (\xp, 0.54) {\lbl};
    }
    \node[anchor=north, font=\fontsize{6.0}{6.8}\selectfont, text=black!75] at (7.5, 0.06) {Real twist exponent $x$ in $U|\cdot|^x$};

    \draw[navy, very thick] (4.14, 2.10) -- (9.74, 2.10);
    \foreach \v in {-1.2, -0.2, 0.8} {
      \pgfmathsetmacro{\xp}{7.5 + 2.8*\v}
      \fill[navy] (\xp, 2.10) circle (2.8pt);
    }
    \node[anchor=east, font=\fontsize{6.0}{6.8}\selectfont\bfseries, text=navy] at (3.92, 2.10) {$b=-0.2,\,h=3$};
    \node[anchor=west, font=\fontsize{5.9}{6.7}\selectfont, text=navy] at (9.96, 2.10) {support $\{-1.2,\,-0.2,\,+0.8\}$};

    \draw[newdark, very thick] (5.26, 1.35) -- (10.86, 1.35);
    \foreach \v in {-0.8, 0.2, 1.2} {
      \pgfmathsetmacro{\xp}{7.5 + 2.8*\v}
      \fill[newdark] (\xp, 1.47) -- (\xp+0.12, 1.35) -- (\xp, 1.23) -- (\xp-0.12, 1.35) -- cycle;
    }
    \node[anchor=east, font=\fontsize{6.0}{6.8}\selectfont\bfseries, text=newdark] at (5.04, 1.35) {$b=+0.2,\,h=3$};
    \node[anchor=west, font=\fontsize{5.9}{6.7}\selectfont, text=newdark] at (11.08, 1.35) {support $\{-0.8,\,+0.2,\,+1.2\}$};
  \end{scope}

  \draw[gray!45, thin] (0.0, 5.25) -- (14.4, 5.25);

  \begin{scope}[yshift=0.0cm]
    \node[anchor=west, font=\footnotesize\bfseries] at (0.0, 4.72) {(b) General unitary case (Lemma~\ref{lem:local-peel}): surviving kernel endpoints $e = b + (h-1)/2$};

    \fill[opengray] (6.1, 0.72) rectangle (7.5, 2.52);
    \fill[softblue!75] (7.5, 0.72) rectangle (8.9, 2.52);
    \fill[priorpale!75] (8.9, 0.72) rectangle (10.3, 2.52);
    \fill[softblue!75] (10.3, 0.72) rectangle (11.7, 2.52);
    \foreach \x in {6.1, 7.5, 8.9, 10.3, 11.7} {
      \draw[black!35, dashed, thin] (\x, 0.72) -- (\x, 2.52);
    }
    \node[font=\fontsize{6.0}{6.8}\selectfont, text=black!75] at (6.8, 2.30) {$h=1$};
    \node[font=\fontsize{6.0}{6.8}\selectfont, text=navy] at (8.2, 2.30) {$h=2$};
    \node[font=\fontsize{6.0}{6.8}\selectfont\bfseries, text=newdark] at (9.35, 2.30) {$h=3$};
    \node[font=\fontsize{6.0}{6.8}\selectfont, text=navy] at (11.0, 2.30) {$h=4$};

    \draw[->, thick] (1.1, 0.72) -- (14.2, 0.72);
    \foreach \v/\lbl in {-2.0/$-2$, -1.5/$-\tfrac{3}{2}$, -1.0/$-1$, -0.5/$-\tfrac{1}{2}$, 0.0/$0$, 0.5/$\tfrac{1}{2}$, 1.0/$1$, 1.5/$\tfrac{3}{2}$, 2.0/$2$} {
      \pgfmathsetmacro{\xp}{7.5 + 2.8*\v}
      \draw[thick] (\xp, 0.72) -- (\xp, 0.58);
      \node[anchor=north, font=\fontsize{6.1}{6.8}\selectfont] at (\xp, 0.54) {\lbl};
    }
    \node[anchor=north, font=\fontsize{6.0}{6.8}\selectfont, text=black!75] at (7.5, 0.06) {Real twist exponent $x$ in $U|\cdot|^x$};

    \fill[navy] (9.74, 1.22) circle (3.2pt);
    \fill[newdark] (10.86, 1.36) -- (11.00, 1.22) -- (10.86, 1.08) -- (10.72, 1.22) -- cycle;
    \node[anchor=north, font=\fontsize{5.7}{6.5}\selectfont\bfseries, text=navy] at (9.68, 1.08) {$e_-$};
    \node[anchor=north, font=\fontsize{5.7}{6.5}\selectfont\bfseries, text=newdark] at (10.94, 1.08) {$e_+$};

    \draw[barred, very thick, <->] (9.76, 1.40) to[out=55, in=125] (10.84, 1.40);
    \node[fill=white, draw=barred!70, thick, rounded corners=1.5pt, inner sep=2.5pt, font=\fontsize{5.8}{6.6}\selectfont\bfseries, text=barred] (pairpill) at (9.15, 3.06) {paired: $e_+ = h - 1 - e_- = 1.2$};
    \draw[barred!85, thick, ->] (10.04, 2.86) -- (10.04, 1.86);

    \node[anchor=west, draw=navy, thick, rounded corners=2pt, fill=white, align=left, font=\fontsize{5.9}{6.8}\selectfont, inner sep=4pt] (emin) at (0.15, 3.88) {
      Smallest remaining endpoint $e_{\min}=0.8$\\
      must come from $b\le 0$, trapping\\
      $\frac{h-2}{2} < e_{\min} \le \frac{h-1}{2} \implies \boldsymbol{h=3,\; b=-0.2}$.
    };
    \draw[navy, thick, ->] (emin.south) |- (9.52, 1.22);

    \node[anchor=east, draw=newdark, thick, rounded corners=2pt, fill=white, align=left, font=\fontsize{5.9}{6.8}\selectfont, inner sep=4pt] (iter) at (14.35, 3.88) {
      Delete $e_{\min}$ and partner\\
      $h-1-e_{\min}$, then iterate\\
      to recover all $(b,h)$.
    };
    \draw[newdark, thick, ->] (iter.south) |- (11.10, 1.22);
  \end{scope}
\end{tikzpicture}%
}
\caption{Reconstructing local $\SL_2$ monodromy on a fixed unitary Weil line $U|\cdot|^x$ (illustrated by the paired complementary-series blocks $U|\cdot|^{\pm 0.2}\otimes\Sp(3)$, plotted with circles for $b=-0.2$ and diamonds for $b=+0.2$). \textbf{(a)}~When $p$-adic Galois attachments are available (Lemma~\ref{lem:weil-support}), the full arithmetic progressions~\eqref{eq:ug-interval} (nested within each $\mathbb{Z}$-translate, and staggered across distinct translates here) determine every block via multiplicity level sets. \textbf{(b)}~Without regularity (Lemma~\ref{lem:local-peel}), varying local extensions and finite-order characters recovers only the monodromy-kernel endpoints $e=b+(h-1)/2$; pairing ensures that the smallest remaining endpoint $e_{\min}$ has $b\le 0$, pinning $h$ inside the unique half-integer bucket $(\frac{h-2}{2},\frac{h-1}{2}]$ and cancelling its partner $h-1-e_{\min}$.}\label{fig:local-monodromy}
\end{figure}

\begin{lemma}\label{lem:local-peel}
Let $R,S$ be paired local parameters over $K$. Suppose that for every finite extension $k/K$ and every finite-order character $\chi$ of $k^\times$,
\begin{equation}\label{eq:local-L-eq}
 L_k\bigl(s,R|_{W_k}\otimes\chi\bigr)
 = L_k\bigl(s,S|_{W_k}\otimes\chi\bigr).
\end{equation}
Then $R\simeq S$.
\end{lemma}

\begin{proof}
First determine $D(R)$ up to isomorphism. By~\eqref{eq:kernel-ep}, $D(R)$ is semisimple and commutes with restriction and character twists. Every irreducible Weil representation appearing on either side has finite inertia image; a positive power of Frobenius centralizes this image and therefore acts as a scalar by Schur's lemma, so an unramified twist makes that power act trivially, leaving a finite-image representation. All these finite parts factor through a common finite Galois quotient $Q$ of $G_K$ (using the equivalence of finite quotients of $W_K$ and $G_K$: modulo a Frobenius-stable open subgroup of inertia, a finite cyclic Frobenius image extends continuously from integral to profinite powers).

For each $g\in Q$, let $k$ be the subfield fixed by $\langle g\rangle$. Restricted to $W_k$, both $D(R)$ and $D(S)$ split into sums of characters. For each inertia character that occurs, take its inverse on $\mathcal{O}_k^\times$ and extend it by value $1$ on a uniformizer; this gives a finite-order character $\chi$ of $k^\times$ even if the unramified part has infinite order. Twisting by $\chi$ selects precisely the characters with that inertia restriction, and the reciprocal Euler polynomial in~\eqref{eq:local-L-eq} records their multiset of values on the uniformizer. Hence $D(R)|_{W_k}\simeq D(S)|_{W_k}$. As $g$ ranges over $Q$, these subgroups $W_k$ cover $W_K$, so equality of traces and semisimplicity yield $D(R)\simeq D(S)$.

Now group the constituents of $D(R)$ by their unitary part $U$, recovering real exponents from $|\det|$ as in Lemma~\ref{lem:weil-support}. For each $U$, let $e$ be the smallest remaining real exponent. It must come from a block with centre $b\le 0$, because any block with $b>0$ has a paired partner with strictly smaller endpoint. Hence the monodromy length $h$ is the unique positive integer satisfying
\[
 \frac{h-2}{2} < e \le \frac{h-1}{2}.
\]
Set $b=e-(h-1)/2$. Delete one occurrence of $e$ and, if $b<0$, one occurrence of $h-1-e$ (the endpoint of the partner block with centre $-b$). The remaining multiset again arises from a paired sum, and iterating recovers every block $(U,b,h)$ including its monodromy length.
\end{proof}

Unlike Lemma~\ref{lem:weil-support}, where the full semisimple Weil support was available, here only one endpoint per block is observed, and pairing is what determines on which side of zero the centre lies.

\subsection{Realizing a prescribed finite completion}\label{sec:realize-comp}

\begin{lemma}\label{lem:global-field}
Let $B$ be a CM number field and let $v$ be a finite place of $B$. Given any finite extension $k/B_v$, there exist a solvable Galois extension $J/B$ with $J$ CM, an intermediate field $D$, and a place $w$ of $D$ above $v$ such that $D_w\simeq k$ over $B_v$.
\end{lemma}

\begin{proof}
Let $A=B^+$ be the maximal totally real subfield of $B$, put $u=v|_A$, and embed the local fields in an algebraic closure of $A_u$. Choose a finite Galois extension $T/A_u$ containing $k$; its Galois group is solvable (wild inertia is a $p$-group, tame inertia is cyclic, and the residue extension is cyclic), so $T/A_u$ refines to a tower of prime cyclic steps.

Starting from $A$, build a tower of totally real fields with distinguished completions matching the successive local fields: at each prime cyclic step prescribe the local character cutting out the desired local extension together with the trivial character at every real place. By Grunwald--Wang~\cite[Theorem~2.2]{SW} (where the special case requires an exponent divisible by $8$), these extend to a global character of the same prime order; the prescribed local order forces the global degree and produces the target completion with all real places split.

Let $M_0$ be the normal closure over $A$ of the top field of this tower. It is totally real and solvable over $A$ (each step over the preceding normal closure is a compositum of conjugate cyclic extensions). Set $J=M_0 B$, which is CM and solvable Galois over $B$. Because $B/A$ is imaginary quadratic and $M_0$ is totally real, they are linearly disjoint over $A$, so one may choose a place $z$ of $J$ compatible with the chosen embeddings. Then $J_z\supseteq T\supseteq k$; identifying $\Gal(J_z/B_v)$ with the decomposition group in $\Gal(J/B)$, put
\[
 H = \Gal(J_z/k),\qquad D = J^H,\qquad w = z|_D.
\]
The decomposition group of $J/D$ at $z$ is precisely $H$, giving $D_w=k$, and $D\supseteq B$ is CM.
\end{proof}

\begin{lemma}\label{lem:cm-char}
Let $D$ be a CM number field. There exists a unitary algebraic Hecke character $\theta_0$ of $D$, unramified at all finite places, whose first exponents at the embeddings of $D$ are pairwise distinct and may be chosen with pairwise distances exceeding any prescribed bound. Moreover, $\theta_0$ may be multiplied by a finite-order Hecke character with arbitrary prescribed finite-order components at finitely many finite places.
\end{lemma}

\begin{proof}
Choose one representative $\tau$ from each complex-conjugate pair of embeddings of $D$ and distinct positive integers $b_\tau$, all divisible by the order of the group of roots of unity in $D$. Define the archimedean character $\prod_\tau (z_\tau/\bar z_\tau)^{b_\tau}$. For any unit $u\in\mathcal{O}_D^\times$, the ratio $u/\bar u$ is an algebraic unit with all archimedean absolute values equal to $1$, hence a root of unity; thus the character kills global units. Its inverse on principal fractional ideals is well defined and extends to the full fractional ideal group by divisibility of the circle group, yielding an unramified unitary algebraic Hecke character $\theta_0$ with exponents $\pm b_\tau$. Scaling all $b_\tau$ gives arbitrary separation. For the finite-order factor, apply Grunwald--Wang~\cite[Theorem~2.2]{SW} with a common multiple of the local orders (allowing twice that exponent globally in the special case); this factor is trivial at every complex place.
\end{proof}

For any character $\theta$ produced by Lemma~\ref{lem:cm-char} and any CM subfield $C\subseteq D$ such that $D$ lies in a solvable CM Galois extension of $C$, denote its strong cuspidal induction by $T_{D/C}(\theta)$, which exists by Corollary~\ref{cor:char-ind} (requiring distinctness of exponents only above each embedding of $C$). Its local parameters are bounded Weil representations with trivial monodromy at every finite place, including ramified places, being induced from unitary characters.

\subsection{Isolating one factor by functional equations}\label{sec:func-eq}

Write $\Lambda$ for a completed $L$-function including archimedean factors (with conductor and root number absorbed on the opposite side). The standard and Rankin--Selberg $L$-functions used below admit meromorphic continuation and functional equations relating them to their duals up to a nowhere-vanishing factor $a\exp(bs)$~\cite[Theorems~4.1--4.3]{Co}. At every place, the Rankin--Selberg local factor equals the standard factor of the tensor product of local parameters by compatibility with the local Langlands correspondence~\cite{HT,He} and its archimedean counterpart; these statements apply multiplicatively to isobaric sums.

The Artin $L$-functions needed below, twisted by arbitrary unitary Hecke characters of the field of definition, likewise admit meromorphic continuation and functional equations of this form: by Brauer induction~\cite[Ch.~10]{Se}, a finite-image representation is a $\mathbb{Z}$-linear combination of inductions of finite characters; pulling back the unitary character to each inducing field and applying Hecke functional equations yields the continuation and functional equation (with dual characters on the dual side).

For an extension $k/K$ of local fields, a parameter $P$ over $K$, and a parameter $Q$ over $k$, the local induction identity states
\begin{equation}\label{eq:local-ind-L}
 L_K\bigl(s,P\otimes\Ind_{W_k}^{W_K}Q\bigr)
 = L_k\bigl(s,P|_{W_k}\otimes Q\bigr).
\end{equation}
Tensor projection reduces~\eqref{eq:local-ind-L} to invariance of standard factors under induction. At a finite place, the monodromy kernel of the induction is the induction of the kernel, whose inertia invariants form a cycle of length $f$ (the residue degree) of copies of the original inertia invariants with return map equal to the original Frobenius, substituting $q_K^{-fs}=q_k^{-s}$ into the Euler polynomial. At infinity, the only field change is $\mathbb{C}/\mathbb{R}$, where the induction of $(z/|z|)^j|z|_{\mathbb{C}}^b$ has factor $\Gamma_{\mathbb{C}}(s+b+|j|/2)$ (including $j=0$ by the duplication formula), with $\Gamma_{\mathbb{R}}(s)=\pi^{-s/2}\Gamma(s/2)$ and $\Gamma_{\mathbb{C}}(s)=2(2\pi)^{-s}\Gamma(s)$. For a finite \'etale algebra that is a product of local fields, the right-hand side of~\eqref{eq:local-ind-L} multiplies over the factors.

\begin{lemma}\label{lem:isolate-factor}
Suppose two completed $L$-functions with functional equations as above agree locally outside finitely many places, and likewise their dual products. Suppose every exceptional local factor for both products and their duals is holomorphic and nonzero on $\RePart s\ge 1/2$. Then the product of the exceptional ratios is entire and nowhere vanishing. In particular, if after regrouping at most one finite place carries an uncancelled ratio, that finite ratio is identically $1$.
\end{lemma}

\begin{proof}
In a right half-plane the quotient of the completed products equals the finite product of exceptional local ratios, continuing meromorphically to $\mathbb{C}$. On $\RePart s\ge 1/2$ this finite product is holomorphic and nonzero by hypothesis. On $\RePart s\le 1/2$, dividing the functional equations reduces it to the corresponding dual product at $1-s$, which is again holomorphic and nonzero. (Disjointness of zeros of the original products and equality of epsilon factors are not required.)

A single remaining finite ratio is a rational function of $q^{-s}$ taking value $1$ at $q^{-s}=0$. If nonconstant, it has a zero or pole at some nonzero finite value, creating an infinite vertical progression of singularities of the ratio or its inverse; gamma factors and their inverses have divisors supported on finitely many horizontal lines and cannot cancel such a progression.
\end{proof}

To verify the $\RePart s\ge 1/2$ condition in Lemma~\ref{lem:isolate-factor}: at a finite place, a paired block~\eqref{eq:ug-block} has its rightmost possible pole at $-b-(h-1)/2<1/2$ by~\eqref{eq:kernel-ep}; at a complex place, $(z/|z|)^j|z|_{\mathbb{C}}^b$ gives $\Gamma_{\mathbb{C}}(s+b+|j|/2)$; at a real place, $\sgn^\epsilon|\cdot|^b$ gives $\Gamma_{\mathbb{R}}(s+b+\epsilon)$ and induced planes give $\Gamma_{\mathbb{C}}$ factors, with $|\RePart b|<1/2$ throughout by the unitary generic bound~\cite[\S1.1]{BB}. All these bounds persist under restriction, induction, and tensoring by bounded Weil representations with trivial monodromy, which suffices for all products below.

\subsection{Three comparisons over CM fields}\label{sec:cm-cmp}

The finite-place assertions of Theorem~\ref{thm:D} are established first when the base fields are CM. Let $B$ be the field over which the two parameter families are compared, $v$ the finite place under test, and $k/B_v$, $\chi$ arbitrary as in Lemma~\ref{lem:local-peel}. Choose $D/B$ and $w\mid v$ with $D_w=k$ via Lemma~\ref{lem:global-field}. Collect into a finite set $S_0$ of places of $B$ the place $v$, all exceptions to the weak match, and all ramification places of both families. Using Lemma~\ref{lem:cm-char}, choose $\theta$ on $D$ with $\theta_w=\theta_{0,w}\chi$, and at every other finite place $x\neq w$ of $D$ lying over $S_0$ (including other places over $v$) prescribe sufficiently deep ramification of $\theta_x$ so that both tested local factors at $x$ equal $1$. (Pick an open subgroup of inertia acting trivially on both restricted Weil parts; a finite-order character nontrivial on that subgroup kills both spaces of inertia invariants, and likewise for the dual products. Ramification of $\theta$ outside $S_0$ is harmless because unramified Euler polynomials already identify the full unramified parameters.)

\subsubsection*{The Artin problem.}
With $B$ the field of definition of $\rho$, compare
\begin{equation}\label{eq:cmp-artin}
 \Lambda_B\bigl(s,\Sigma\times T_{D/B}(\theta)\bigr),\qquad
 \Lambda_D\bigl(s,\rho|_{G_D}\otimes\theta\bigr).
\end{equation}
The second product satisfies the functional equation of Section~\ref{sec:func-eq}. By~\eqref{eq:local-ind-L}, the first has at each place $x$ of $D$ the local factor of $\phi_{x|_B}(\Sigma)|_{W_{D_x}}\otimes\theta_x$, localizing the finite comparison strictly to $w$.

\subsubsection*{Base change.}
With $B=E$, compare
\begin{equation}\label{eq:cmp-bc}
 \Lambda_E\bigl(s,\Pi\times T_{D/E}(\theta)\bigr),\qquad
 \Lambda_F\bigl(s,\pi\times T_{D/F}(\theta)\bigr).
\end{equation}
Both test cusps exist: composing over $L$ the $F$-conjugates of a solvable CM Galois overfield of $D/E$ gives a solvable CM Galois extension of $F$ containing $D$, and the exponents of $\theta$ separate all embeddings of $D$ (in particular those above each embedding of $F$). Rewriting~\eqref{eq:cmp-bc} over $D$ via~\eqref{eq:local-ind-L}, the second product tests the restriction prescribed in~\eqref{eq:bc-def} by transitivity of restriction.

\subsubsection*{Automorphic induction.}
With $B=F$, decompose the finite \'etale algebra
\[
 E\otimes_F D = \prod_i M_i,\qquad \theta_i = \theta\circ N_{M_i/D},
\]
and compare
\begin{equation}\label{eq:cmp-ind}
 \Lambda_F\bigl(s,\Pi\times T_{D/F}(\theta)\bigr),\qquad
 \prod_i \Lambda_E\bigl(s,\pi\times T_{M_i/E}(\theta_i)\bigr).
\end{equation}
Each $M_i$ embeds into the compositum of $L$ and the field $J$ of Lemma~\ref{lem:global-field}, which is solvable Galois and CM over $F$. For any fixed embedding of $E$, distinct extensions to $M_i$ restrict distinctly to $D$ because the two images generate $M_i$; hence the first exponents of $\theta_i$ above each embedding of $E$ are distinct, ensuring existence of every $T_{M_i/E}(\theta_i)$ (including $M_i=E$).

At every place of $F$, Mackey's formula restricts the sum of local inductions of $\theta$ to each completion of $E$, producing the inductions of the characters $\theta_i$ from the corresponding completions of the $M_i$ (as factors of the local tensor product are indexed by double cosets). Applying~\eqref{eq:local-ind-L} first over $E$ and then over $D$ identifies the right-hand side of~\eqref{eq:cmp-ind} with the test of the full induced parameter~\eqref{eq:ind-def} restricted to completions of $D$, without invoking any base change of $\pi$ to $M_i$.

In all three comparisons~\eqref{eq:cmp-artin}--\eqref{eq:cmp-ind}, Lemma~\ref{lem:isolate-factor} applies by Section~\ref{sec:func-eq} and forces equality of the local factors at $w$. Removing the constant shift of $q_w^{-s}$ caused by the unramified character $\theta_{0,w}$ yields~\eqref{eq:local-L-eq}, and Lemma~\ref{lem:local-peel} proves equality of the full local parameters at $v$.

\subsection{Real base fields and the archimedean places}\label{sec:real-arch}

When a base field is totally real and $v$ is a specified finite place, choose a quadratic CM extension $C$ (over $B$ in~(1), or over $F$ linearly disjoint from $L$ in~(2)) split at $v$ (or the place of $F$ below $v$); weak approximation supplies negative signs at every real place, a local square at the target finite place, and valuation $1$ at a new odd prime unramified in $L$. Cyclically base-change all automorphic sums to the composita with $C$ (restricting $\rho$ in~(1), and using $E\otimes_F C=EC$ inside the solvable CM Galois extension $LC/C$ in~(2)). Weak matching persists by transitivity in base change and Mackey's formula in induction, including at split places. Applying the CM result at a place above $v$ gives the desired local equality over the original completion.

Archimedean places are resolved in three steps:
\begin{enumerate}
\item For~(1) over a CM field, compare the untwisted completed standard $L$-functions. All finite factors agree, so by Lemma~\ref{lem:isolate-factor} the ratio of gamma factors is entire and nowhere vanishing. At each complex place, the finite-image parameter is trivial on $\mathbb{C}^\times$, contributing one pole at $s=0$ per dimension; on the automorphic side, a complex character contributes at most one pole at $s=0$, and contributes one only when $j=b=0$. Equality of total pole orders at $s=0$ forces triviality at every complex place. Over a totally real field, quadratic CM base change then identifies the restrictions to $W_{\mathbb{C}}$ at every real place.
\item For base change in~(2), pass to a top field in which all infinite places of $E$ split completely---namely $L$ when $E$ is CM, and the normal closure of $E/F$ inside $L$ (which is totally real) when $E$ is totally real. Both cyclic tower base changes to this top field agree at good places, hence everywhere by isobaric uniqueness. For induction in~(2), base-change $\Pi$ to $L$ and compare with the isobaric sum over the $F$-embeddings of $E$ into $L$ of the corresponding conjugate changes of $\pi$ to $L$; Mackey's formula and isobaric uniqueness identify these two sums. This settles all complex places, all real places staying real, and the restrictions to $W_{\mathbb{C}}$ at all remaining real places.
\item At each remaining real place, conjugate pairs of distinct complex characters determine their induced planes uniquely. For a conjugation-invariant character $|\cdot|_{\mathbb{C}}^b$, only the sum of multiplicities of its two $W_{\mathbb{R}}$-extensions (trivial and sign) is known so far. To find their difference, compare the completed standard products on both sides twice: first untwisted, and then twisted by a quadratic Hecke character negative at this single real place and positive at all other real places (supplied by weak approximation). In the induction case the twisted product on the right is that of $\pi$ twisted by the norm pullback to $E$ via~\eqref{eq:local-ind-L}; in the Artin case it is the corresponding Artin twist. All finite factors agree in both comparisons, so Lemma~\ref{lem:isolate-factor} equates total gamma pole orders. Induced planes cancel and are invariant under sign twists, while at $s=-b$ only real lines of exponent $b$ and trivial sign contribute a pole (since the real parts of any two exponents differ by strictly less than $1$). Subtracting the twisted pole-order equality from the untwisted one cancels all other places and recovers the difference of the two multiplicities at the chosen real place, fixing every sign.
\end{enumerate}
This completes the proof of Theorem~\ref{thm:D}. \qed

\section{Arithmetic applications}\label{sec:apps}

The field setup $F\subseteq E\subseteq L$ of Section~\ref{sec:fields} remains in force, with unitary normalization in analytic statements unless indicated otherwise.

\subsection{Symmetric powers and the direction of transfer}\label{sec:sympow}

\begin{proposition}\label{prop:sym}
Let $F$ be totally real and let $f$ be a non-CM regular algebraic cuspidal representation of $\GL_2(\mathbb{A}_F)$. For every $m\ge 1$, the $m$-th symmetric power of $f$ has a strong cuspidal base change $\Pi_{m,E}$ to every intermediate field $E$, with local parameters
\begin{equation}\label{eq:sym-param}
 \phi_w(\Pi_{m,E}) = \Sym^m\bigl(\phi_v(f)|_{W_{E_w}}\bigr),\qquad w\mid v.
\end{equation}
The same conclusion holds after twisting the $m$-th symmetric power by any Hecke character over $F$ (with that character restricted to $E$ in~\eqref{eq:sym-param}), and in particular after twisting $f$ itself. Moreover, if $E\neq F$, no cuspidal representation over $F$ can weakly match the automorphic induction from $E$ to $F$ of $\Pi_{m,E}$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:inf-temp} in rank two, the real components of $f$ are essentially discrete series. Newton and Thorne~\cite[Theorem~A]{NT} construct a cusp $\Pi_m$ over $F$ of rank $m+1$ with $\Sym^m$ local parameter at every place. If $u_\tau>v_\tau$ are the infinitesimal exponents of $f$ at $\tau$, the exponents of $\Pi_m$ at $\tau$ are
\begin{equation}\label{eq:sym-exp}
 (m-j)u_\tau + jv_\tau,\qquad 0\le j\le m,
\end{equation}
which are distinct and lie in $m/2+\mathbb{Z}$; the shift $(1-(m+1))/2$ equals $m$ times the rank-$2$ shift $-1/2$.

Let $V=r_{p,\iota}(f)$. Then $V$ is irreducible (otherwise its two de Rham lines would yield unitary Hecke characters by Section~\ref{sec:galois} whose sum would match a cusp at good places). If $V$ became reducible over some finite extension, restricting to a normal core preserves semisimplicity and distinct weights rule out equal lines, so the full group would permute two distinct lines. The resulting quadratic character would self-twist $V$ and hence $f$, making $f$ induced from a quadratic extension in which no real place can split (as two real lines cannot form a discrete-series plane), contradicting the non-CM hypothesis.

The identity component of the algebraic Zariski closure of the image of $V$ therefore acts irreducibly, so its projective image is $\PGL_2$ (every proper connected algebraic subgroup of $\PGL_2$ is solvable and stabilizes a line). Taking derived Lie algebras shows that the identity component contains $\SL_2$. Every finite-index subgroup shares the same connected algebraic closure, so $\Sym^m V$ remains irreducible on every finite-index subgroup.

Good comparison gives $r_{p,\iota}(\Pi_m)\simeq\Sym^m V$. By~\eqref{eq:top-decomp} (or good comparison over a CM top field), $\BC_{L/F}(\Pi_m)$ is a single cusp with irreducible Galois attachment, so condition~(H) holds. Theorem~\ref{thm:B} then establishes~\eqref{eq:sym-param}, since symmetric powers commute with restriction while retaining the auxiliary $\SL_2$. Character twists follow by tensor projection; note that~\cite{NT} is invoked only over the totally real base field $F$, even when $E$ is CM.

Finally, suppose a cusp $Y$ over $F$ weakly matches the induction from $E$ to $F$ of $\Pi_{m,E}$. Unitarizing the symmetric powers and applying the same real shift to $Y$ makes $\omega_Y$ unitary by good determinants, and projection at good places yields
\[
 L_F^S(s,Y\times\Pi_m^\vee) = L_E^S(s,\Pi_{m,E}\times\Pi_{m,E}^\vee).
\]
The right-hand side has a simple pole at $s=1$, whereas the left-hand side is holomorphic there when $[E:F]>1$ because the ranks are unequal, a contradiction. The same argument excludes reverse cuspidal induction to any strictly smaller intermediate field.
\end{proof}

Two positive induction statements follow directly from Theorem~\ref{thm:C}:
\begin{enumerate}
\item If $E$ is totally real and $f$ is a non-CM regular algebraic cusp on $\GL_2(\mathbb{A}_E)$ with spreads $h_\tau=u_\tau-v_\tau$ (the midpoint is independent of $\tau$ by Lemma~\ref{lem:inf-temp}), then by~\eqref{eq:sym-exp} the joint regularity condition of Theorem~\ref{thm:C} is pairwise disjointness of $\{(m-2j)h_\tau : 0\le j\le m\}$ across all $\tau$ above each embedding of $F$. Whenever this holds, $\Sym^m f$ admits strong cuspidal induction of rank $(m+1)[E:F]$ to $F$. (For $[E:F]>1$, this condition fails for even $m$ via $0$ and for parallel weight in every degree; for odd $m$ it reduces to checking positive odd multiples through $m$. The test is sufficient, and its failure alone does not imply non-cuspidality.)
\item If $E$ is CM, twisting $\Pi_{m,E}$ in~\eqref{eq:sym-param} by a character from Lemma~\ref{lem:cm-char} whose exponents are separated by more than the total spread of~\eqref{eq:sym-exp} preserves regular algebraicity and irreducibility over $L$ while making the translated lists disjoint above every embedding of $F$. Theorem~\ref{thm:C} then yields strong cuspidal induction to $F$, with infinitely many distinct infinity types as the shifts scale.
\end{enumerate}
For a non-dihedral regular algebraic cusp on $\GL_2$ over a CM starting field, the identical Zariski-image argument applies, so any strong unitary isobaric $\Sym^m$ lift has a single cuspidal constituent and satisfies Theorem~\ref{thm:B}; in particular, the small-rank transfers recalled next supply this for $m=2,3,4$ over CM fields (taking powers in increasing order so cuspidality of the cube is known before applying the fourth-power lift).

\subsection{Elliptic curves and tensor products}\label{sec:ec-tensor}

The small-rank functorial transfers invoked below are summarized once here (in unitary normalization, matching tensor parameters at every place without requiring regularity): the $\GL_2\times\GL_2$ Rankin--Selberg product of Ramakrishnan~\cite[\S2.2 and Theorem~M]{Ra} and Kim~\cite[Proposition~5.1.5]{Ki}; the $\GL_2\times\GL_3$ product and symmetric cube of Kim and Shahidi~\cite[Theorems~A, B, and~5.1]{KS}; the adjoint lift of Gelbart and Jacquet~\cite{GJ} (also~\cite[Corollary~5.1.7]{Ki}, recovering local parameters by cancelling the trivial character from $\pi\boxtimes\pi^\vee$); and, whenever the symmetric cube is cuspidal, Kim's fourth-power transfer~\cite[Theorem~7.3.2]{Ki} (twisting $A_4=\Sym^4\otimes\omega^{-1}$ back by $\omega$). Absence of regularity requirements in these transfers will be crucial in Section~\ref{sec:a5-types}.

\begin{corollary}\label{cor:ec}
Let $X/F$ be a modular non-CM elliptic curve over a totally real field $F$. Over every intermediate field $E\subseteq L$, its first \'etale cohomology and all positive symmetric powers thereof admit cuspidal automorphic realizations with the prescribed local parameters after weight normalization, and their finite $L$-functions are entire.
\end{corollary}

\begin{proof}
Start from the parallel weight-two Hilbert cusp $f$ matching $X$ at good places (modularity over $F$ is known, for example, over real quadratic~\cite[Theorem~1]{FLHS} and totally real cubic fields~\cite[Theorem~4]{DNS}). Let $V_X=H^1_{\text{\'et}}(X_{\overline{F}},\overline{\mathbb{Q}}_p)$ with geometric Frobenius, so good roots have absolute value $\sqrt{q_v}$ and $V_X$ is the dual of the rational Tate module. By Faltings~\cite{Fa}, $V_X$ is semisimple on every finite restriction with scalar endomorphism ring (as $\operatorname{End}_{\overline{F}}(X)=\mathbb{Z}$), hence remains absolutely irreducible after every finite restriction. For the unitary weight-two cusp with $t=-1/2$ in~\eqref{eq:r-t-def}, good comparison gives $r^{[-1/2]}_{p,\iota}(f)\simeq V_X$, ruling out any quadratic self-twist by Schur's lemma on the index-two kernel.

At any finite place $v$, choose $p$ distinct from its residue characteristic and normalize the elliptic parameter by $|\cdot|^{1/2}$ to unitary weight. At potential good reduction the parameter becomes unramified with unit-modulus eigenvalues after a finite extension (zero monodromy, bounded Weil image); at potential multiplicative reduction the Tate curve yields a length-two special block centred at $0$ up to a quadratic twist~\cite[\S\S14--15]{Ro}. Thus the normalized elliptic parameter satisfies~\eqref{eq:ug-block}, matches the semisimple Weil support of $f$ via~\eqref{eq:weil-support}, and hence agrees with $\phi_v(f)$ including monodromy by Lemma~\ref{lem:weil-support}. At infinity, the weight-two plane matches the normalized first cohomology. Applying~\eqref{eq:sym-param} gives the cuspidal realizations; restoring weight $m$ shifts $s$ to $s-m/2$, and since the completed $L$-function of a cusp of rank at least two is entire, dividing by its archimedean gamma factors leaves the finite $L$-function entire.
\end{proof}

\begin{proposition}\label{prop:tensor}
Let $f,g$ be regular algebraic cuspidal representations over $F$ of ranks $2$ and $r\in\{2,3\}$. Then $f\boxtimes g$ admits strong isobaric base change to every $E$, with no distinctness requirement on the sums of exponents. If $X,Y$ are modular non-CM elliptic curves over a totally real field $F$ that are not isogenous over $\overline{F}$, then both
\begin{equation}\label{eq:ec-tensors}
 H^1(X)\otimes H^1(Y),\qquad H^1(X)\otimes\Sym^2 H^1(Y)
\end{equation}
admit cuspidal realizations over every $E$, after weight normalization.
\end{proposition}

\begin{proof}
Base-change $f$ and $g$ separately to $E$ via Theorem~\ref{thm:A} and form the pairwise tensor products of their cuspidal constituents (rank one giving a character twist, and higher-rank pairs covered by the transfers above). At every place, tensor products distribute over direct sums and commute with restriction (also permitting independent Hecke twists of $f$ and $g$).

For the second assertion, let $f,g$ be the unitary binary forms attached to $X,Y$. By Corollary~\ref{cor:ec}, their base changes $f_E,g_E$ and $\Sym^2 g_E$ remain cuspidal, and $f_E,g_E$ are non-dihedral. By~\cite[Theorem~M]{Ra}, non-cuspidality of $f_E\boxtimes g_E$ forces $f_E$ and $g_E$ to be twist-equivalent; by Ramakrishnan and Wang~\cite[Theorem~A]{RW}, non-cuspidality of $f_E\boxtimes\Sym^2 g_E$ forces $\Sym^2 g_E$ to be a twist of $\Ad f_E$. In either case $\Ad g_E\simeq \Ad f_E\otimes\nu$ for a character $\nu$. Taking determinants gives $\nu^3=1$, while self-duality makes $\nu^2$ a self-twist of $\Ad f_E$. By the $\SL_2$-image argument of Proposition~\ref{prop:sym}, the attached Galois adjoint is irreducible even on the kernel of $\nu^2$, so good comparison and Schur's lemma force $\nu^2=1$ and hence $\nu=1$.

Thus the adjoint Galois representations over $E$ are isomorphic. An intertwiner sends one invariant trace form on $\mathfrak{sl}_2$ to a scalar multiple of the other; rescaling over $\overline{\mathbb{Q}}_p$ and negating if needed produces an element of $\SO_3=\PGL_2$, making the two binary representations projectively equivalent. Since both share the same cyclotomic determinant, the character relating them has square $1$, so they become isomorphic over a quadratic extension of $E$, contradicting Faltings's isogeny theorem~\cite{Fa}. The local cohomological identifications already held before taking tensors by Corollary~\ref{cor:ec}.
\end{proof}

The same argument establishes cuspidality of $f_E\boxtimes g_E$ and $f_E\boxtimes\Sym^2 g_E$ for any non-CM regular binary Hilbert forms whose projective Galois representations never become equivalent over any finite extension. Notice that the cohomological weights of~\eqref{eq:ec-tensors} are $0,1,1,2$ and $0,1,1,2,2,3$ (non-regular), yet no regular Galois attachment was required for either tensor.

\subsection{Inertia and Siegel modular forms}\label{sec:siegel}

\begin{lemma}\label{lem:inertia-unram}
Let $\pi$ be a regular algebraic cusp over $F$, and let $P/F$ be the subextension of $L/F$ cut out by the $\Gal(L/F)$-action on the cuspidal constituents of $\BC_{L/F}(\pi)$. Then $P/F$ is unramified at every finite place where $\pi$ is spherical.
\end{lemma}

\begin{proof}
At a finite place $v$ where $\pi$ is spherical, pick a coefficient prime $p$ distinct from its residue characteristic. The transitivity and decomposition of Lemma~\ref{lem:top-cusps} hold even when a real place becomes complex (by Lemma~\ref{lem:inf-temp}): $r^{[t]}_{p,\iota}(\pi)|_{G_L}$ is multiplicity-free by distinctness of labelled weights, each top cusp determines an intrinsic sum of isotypic subspaces, and $G_F$ permutes these sums compatibly with its action on the constituents.

By~\eqref{eq:weil-support}, the semisimplified Weil action at $v$ is trivial on inertia, so every inertia element acts unipotently on $r^{[t]}_{p,\iota}(\pi)$ via the monodromy filtration of Proposition~\ref{prop:all-finite}. A unipotent operator permuting finitely many subspaces fixes each subspace individually: some positive power fixes each subspace, and the operator itself is a polynomial in that power by the finite binomial expansion of a unipotent root. Thus inertia at $v$ acts trivially on the constituents; varying $p$ with $v$ is valid because the set of constituents is independent of $p$.
\end{proof}

Consequently, if $\pi$ is spherical at all finite places and $F$ has narrow class number $1$, then $P=F$: any nontrivial solvable Galois group would have a nontrivial abelian quotient unramified at all finite places, contradicting class field theory. By transitivity, $\BC_{L/F}(\pi)$ and every intermediate base change remain cuspidal.

\begin{corollary}\label{cor:siegel}
Let $f$ be a scalar holomorphic cuspidal Siegel eigenform of degree two and weight $k\ge 3$ for $\Sp_4(\mathbb{Z})$, outside the Saito--Kurokawa class. Both its degree-four spin lift and its degree-five standard lift to general linear groups admit strong cuspidal base changes to every intermediate field of any totally real or CM solvable Galois extension of $\mathbb{Q}$.
\end{corollary}

\begin{proof}
Pitale, Saha, and Schmidt~\cite[\S5.1, Theorems~5.1.2 and~5.1.5]{PSS} construct both cuspidal lifts with the prescribed local parameters, spherical at every finite place. By~\cite[(242)]{PSS} (in the numbering of \texttt{arXiv:1106.5611v3}), the four angular indices on $W_{\mathbb{C}}$ are $\pm(2k-3),\pm 1$, giving rank-$4$ infinitesimal exponents $\pm(2k-3)/2,\pm 1/2$. For the rank-$5$ standard lift, taking the six pairwise sums and removing the zero for the invariant line as in~\cite[(256)]{PSS} yields $k-1,k-2,0,2-k,1-k$. Both lists are distinct and lie in the regular algebraic lattice. Theorem~\ref{thm:A} and Lemma~\ref{lem:inertia-unram} over $\mathbb{Q}$ finish the proof.
\end{proof}

This corollary concerns the two $\GL$-lifts; the first cohomology of a general abelian surface has repeated weights $0,0,1,1$, so regularity alone does not apply to it (though for a surface isogenous over $F$ to a product of two modular elliptic curves, one may base-change the binary factors separately and take their isobaric sum).

\subsection{Twists by finite representations}\label{sec:finite-twists}

Let $\pi$ be the unitary normalization of a regular algebraic cusp of rank $n\ge 2$ over $F$. For a finite-image complex representation $\rho$ of $G_F$, write $L_{F,\mathrm{fin}}(s,\pi\otimes\rho)$ for the product over all finite places of the local standard factors of $\phi_v(\pi)\otimes\rho_v$ (without presupposing automorphy of the twist).

\begin{proposition}\label{prop:fin-twist}
Suppose $\pi$ admits a strong cuspidal base change $\pi_E$ to every intermediate field $E\subseteq L$.
\begin{enumerate}
\item If $\rho=\Ind_{G_E}^{G_F}\tau$ and $\tau$ has a weakly matching unitary cusp $\Sigma$ over $E$, then $L_{F,\mathrm{fin}}(s,\pi\otimes\rho)$ is entire and nonvanishing on $\RePart s\ge 1$.
\item For any $\rho$ factoring through $\Gal(L/F)$, the function $L_{F,\mathrm{fin}}(s,\pi\otimes\rho)$ is meromorphic on $\mathbb{C}$ with neither pole nor zero on $\RePart s\ge 1$. It is entire whenever $\rho$ is an actual direct sum of inductions as in~(1), in particular for any direct sum of monomial representations of $\Gal(L/F)$.
\end{enumerate}
\end{proposition}

\begin{proof}
In~(1), Theorem~\ref{thm:D} and~\eqref{eq:local-ind-L} give
\begin{equation}\label{eq:fin-twist-id}
 L_{F,\mathrm{fin}}(s,\pi\otimes\rho) = L_{E,\mathrm{fin}}(s,\pi_E\times\Sigma).
\end{equation}
The only possible pole of the completed Rankin--Selberg product occurs if $\pi_E\simeq\Sigma^\vee\otimes|\det|^{iu}$ for some $u\in\mathbb{R}$; in fact equality up to any character is impossible. Indeed, such an equality would match the good endomorphism spectra of $\pi_E$ and the finite-image representation $\tau^\vee$. Using the common shift~\eqref{eq:r-t-def} for $\pi_E$ (available since infinity types are restrictions of those of $\pi$), the shift cancels in endomorphisms. The endomorphism representation of a faithful semisimple representation is semisimple (its Zariski closure has trivial unipotent radical, hence is reductive in characteristic zero), so good comparison identifies $\operatorname{End}(r^{[t]}(\pi_E))$ with a finite-image representation. Over a splitting field of $\tau$, $r^{[t]}(\pi_E)$ would act by scalars, contradicting its $n\ge 2$ distinct labelled Hodge--Tate weights (which persist under finite restriction).

By~\cite[Theorems~4.2 and~4.3]{Co}, the completed product is therefore entire and nonzero on $\RePart s\ge 1$. Removing the archimedean factors preserves entireness and introduces neither poles nor zeros on $\RePart s\ge 1$ by the boundedness of $\Sigma$ and Section~\ref{sec:func-eq}, proving~(1).

For~(2), express $\rho$ via Brauer induction as a $\mathbb{Z}$-linear combination of inductions of characters from subgroups of $\Gal(L/F)$ and apply~(1) to each term. The resulting quotient is meromorphic and a unit on $\RePart s\ge 1$ (though denominators may have zeros inside the critical strip); for an actual direct sum of inductions no denominator occurs.
\end{proof}

Part~(1) remains valid after twisting $\tau$ by any finite character of $G_E$ (twisting $\Sigma$ accordingly), and the hypotheses on $\pi$ hold for all symmetric powers in Proposition~\ref{prop:sym} and both Siegel lifts in Corollary~\ref{cor:siegel}.

\subsection{Finite types with an icosahedral quotient}\label{sec:a5-types}

Let $F$ now be totally real. Alongside the solvable extension $L/F$, allow a finite Galois extension $K/F$ with Galois group $H$ fitting into a central extension
\begin{equation}\label{eq:a5-ext}
 1\longrightarrow Z\longrightarrow H\longrightarrow A_5\longrightarrow 1,\qquad Z\subseteq Z(H),
\end{equation}
assuming that every real conjugation maps to a double transposition in $A_5$. No disjointness between $K$ and $L$ is assumed. Put
\[
 G = \Gal(KL/F),\qquad B = \Gal(L/F),
\]
allowing $K=F$ ($H=1$, $G=B$) as a degenerate case.

\begin{lemma}\label{lem:a5-auto}
Every irreducible complex representation of $G$ is a tensor product of pullbacks of irreducibles $\tau$ of $H$ and $\sigma$ of $B$. For every intermediate field $F\subseteq E\subseteq L$, the restriction $\tau|_{G_E}$ is irreducible and admits a strongly matching unitary cusp over $E$.
\end{lemma}

\begin{proof}
The case $H=1$ is trivial. For $H\neq 1$, let $H'=[H,H]$ be the commutator subgroup; it surjects onto the perfect group $A_5$, so $H=H'Z$ and $H'=[H',H']$. Identify $N=\Gal(KL/L)$ with $\Gal(K/(K\cap L))\subseteq H$. Because $H/N$ is solvable, $N\supseteq H'$ and hence $N=H'(Z\cap N)$. Every irreducible of $H$ remains irreducible on $H'$ (since $Z$ acts by scalars), hence also on the image of every $G_E$. Conversely, every irreducible of $N$ extends to $H$ by extending its central character from $Z\cap N$ to $Z$ (well defined on the central product since the actions match on $Z\cap N$). Given an irreducible $W$ of $G$, extending one constituent of $W|_N$ to $\tau$ on $H$ and inflating to $G$ gives
\[
 W \simeq \tau\otimes\Hom_N(\tau,W),
\]
where the multiplicity space is an irreducible representation of $G/N=B$.

By Appendix~\ref{app:a5-types} (Proposition~\ref{prop:a5-types}), forming the fibre product $J$ of $H$ with the two $\SU_2$-double covers of $A_5$ (affording binary representations $U,V$), every irreducible $\tau$ of $H$ pulled back to $J$ is, up to a linear character of $J$, one of the nine representations listed in~\eqref{eq:a5-table}.

To realize $\tau|_{G_E}$ automorphically, fix $E$ and set $E_0=E$ if $E$ is totally real and $E_0=E^+$ if $E$ is CM. Since $E_0\subseteq L$ and $N\supseteq H'$, the projective image of $G_{E_0}$ is still $A_5$. Its two binary projective representations lift by Tate's theorem~\cite[Theorem~5.4]{CM} to continuous finite-image linear representations of $G_{E_0}$ (with discrete complex topology). Both lifts are irreducible (a finite linear group fixing a line in dimension $2$ has abelian projective image), and each real conjugation is a nonscalar involution upstairs, hence has determinant $-1$. Pilloni and Stroh~\cite[Theorem~0.3]{PS} furnish weight-one cuspidal automorphic forms over $E_0$ matching these two lifts; in the CM case, take their quadratic cyclic base changes to $E$ (their projective images remain $A_5$).

Note that any isobaric unitary automorphic match $\Sigma$ to an irreducible finite-image representation $\rho$ is automatically cuspidal: at good places $L_E^S(s,\Sigma\times\Sigma^\vee)=L_E^S(s,\rho\otimes\rho^\vee)$ has pole order $1$ at $s=1$ (by Brauer induction, Hecke nonvanishing, and Frobenius reciprocity), whereas on the automorphic side the pole order equals the sum of squares of cuspidal multiplicities by Section~\ref{sec:analytic}. Theorem~\ref{thm:D} then matches every local parameter.

Applying the small-rank transfers of Section~\ref{sec:ec-tensor} directly to the weight-one forms (or their CM base changes)---requiring no regular algebraicity---realizes $\Ad U$, $\Ad V$, $U\otimes V$, $\Sym^3 U$, and $U\otimes\Ad V$ up to scalar twists (cuspidality of $\Ad V$ and $\Sym^3 U$ follows from the pole argument above, verifying the cuspidality hypothesis of~\cite[Theorem~7.3.2]{Ki} for $\Sym^4 U$). For any element of $G_E$, lifting its $H$-image to $J$ shows that the two finite lifts over $G_E$ differ from $U,V$ by scalars, so the automorphic representation constructed from the matching entry of~\eqref{eq:a5-table} agrees projectively with $\tau|_{G_E}$ after one fixed conjugation. The pointwise scalar quotient is a finite-order character of $G_E$; twisting by the corresponding Hecke character produces a weak match, and the pole argument together with Theorem~\ref{thm:D} completes the proof.
\end{proof}

\subsection{Frobenius classes and elliptic angles}\label{sec:st-cheb}

\begin{theorem}\label{thm:st-cheb}
Let $X/F$ be a modular non-CM elliptic curve over a totally real field $F$, and let $F\subseteq L$ and $K/F$ be as in Section~\ref{sec:a5-types} (with or without the extra field $K$), setting $G=\Gal(KL/F)$. At each good prime $v$ unramified in $KL$, define the Frobenius angle $\theta_v\in[0,\pi]$ by
\[
 2\cos\theta_v = \frac{q_v+1-\#X(\mathbb{F}_{q_v})}{\sqrt{q_v}}.
\]
For every conjugacy class $\mathcal{C}\subseteq G$ and every interval $I\subseteq[0,\pi]$, the primes $v$ satisfying $\Frob_v\in\mathcal{C}$ and $\theta_v\in I$ have natural density among all primes of $F$ equal to
\begin{equation}\label{eq:st-cheb}
 \frac{|\mathcal{C}|}{|G|}\,\frac{2}{\pi}\int_I\sin^2\theta\,d\theta.
\end{equation}
\end{theorem}

For related single and joint angle distributions see Wong~\cite[Theorem~1.1]{Wo}. Note that even for a solvable extension $L/F$, Brauer induction expresses an irreducible character of $\Gal(L/F)$ using elementary subgroups whose fixed fields $E\subseteq L$ need not be reached by any cyclic tower from $F$, so non-normal base change is essential; moreover, the $A_5$-quotient field in~\eqref{eq:a5-ext} need not lie inside any totally real or CM extension, since nontrivial complex conjugations cannot be central in $A_5$.

\begin{proof}
Let $\Pi_m$ be the unitary $\Sym^m$ cusp for $X$ ($m\ge 1$). For any irreducible representation $\rho=\tau\otimes\sigma$ of $G$ as in Lemma~\ref{lem:a5-auto}, write $\sigma$ by Brauer induction on $B=\Gal(L/F)$ as a $\mathbb{Z}$-linear combination of inductions $\Ind_{G_E}^{G_F}\lambda$ of finite characters from intermediate fields $E$. Setting $\rho_\lambda=\tau\otimes\Ind_{G_E}^{G_F}\lambda$ and letting $\Sigma_{\tau,E}$ be the unitary cusp matching $\tau|_{G_E}$ from Lemma~\ref{lem:a5-auto}, tensor projection, Corollary~\ref{cor:ec}, and~\eqref{eq:fin-twist-id} yield
\[
 L_{F,\mathrm{fin}}(s,\Pi_m\otimes\rho_\lambda)
 = L_{E,\mathrm{fin}}\bigl(s,\Pi_{m,E}\times(\Sigma_{\tau,E}\otimes\lambda)\bigr).
\]
By Proposition~\ref{prop:fin-twist}(1), each factor is entire and nonvanishing on $\RePart s\ge 1$. Consequently $L_{F,\mathrm{fin}}(s,\Pi_m\otimes\rho)$ is meromorphic with neither pole nor zero on $\RePart s\ge 1$ (and entire whenever $\sigma$ is monomial). Omitting finitely many bad Euler factors preserves this boundary property by Section~\ref{sec:func-eq}.

At good places $v$, let $g_v=\operatorname{diag}(e^{i\theta_v},e^{-i\theta_v})\in\SU_2$ and put
\[
 a_v = \tr(\Sym^m g_v)\,\tr\rho(\Frob_v).
\]
The Dirichlet series $\sum_v a_v(\log q_v)q_v^{-s}$ equals the negative logarithmic derivative of the incomplete $L$-function minus the higher-prime-power contribution, which converges absolutely and locally uniformly on $\RePart s>1/2$ because the good matrices are unitary. Hence this prime series is holomorphic in a neighbourhood of every point of $\RePart s=1$, and the same holds for its real and imaginary parts (by conjugating at $\bar s$).

Adding a sufficiently large positive multiple of $-\zeta_F'/\zeta_F$ (which has a simple pole of residue $1$ at $s=1$ and is otherwise holomorphic on $\RePart s=1$) makes the coefficients nonnegative. Applying the Wiener--Ikehara theorem~\cite{Ch} and subtracting the same multiple of the prime ideal theorem yields $\sum_{q_v\le x}a_v\log q_v=o(x)$, whence partial summation gives zero prime average. For $m=0$, the required averages are Chebotarev's density theorem.

Since the characters $\tr(\Sym^m g)$ are the irreducible characters of $\SU_2$, their products with the irreducible characters of $G$ span a dense subspace of continuous class functions on $\SU_2\times G$ (by polynomial approximation in $\cos\theta$ and orthogonality of finite characters). The prime averages match product Haar measure on $\SU_2\times G$, whose pushforward to $[0,\pi]$ has density $(2/\pi)\sin^2\theta$ by the Weyl integration formula; endpoints have measure zero, and sandwiching indicator functions from above and below proves~\eqref{eq:st-cheb}.
\end{proof}

Note that only boundary regularity and nonvanishing on $\RePart s\ge 1$ entered Theorem~\ref{thm:st-cheb}; the proof gives no general cancellation of denominator zeros inside the open critical strip for non-monomial Brauer twists.
\section{Discussion}\label{sec:discussion}

The results of this paper show that, once regular algebraic Galois attachments with labelled Hodge--Tate weights~\cite{AHTW} are combined with the primitive semidirect reduction $G=N\rtimes H$ and orbitwise analytic cancellation, the classical normality and polarization barriers in solvable base change collapse completely through rank five and persist in arbitrary rank only when an individual cuspidal constituent over the Galois closure carries at least two irreducible Galois summands of dimension greater than one. At the same time, Theorem~\ref{thm:D} decouples local parameter and $\SL_2$-monodromy recovery from regularity altogether by trading fixed-field twists for induced characters from varying local extensions.

Three natural boundaries mark where the present methods stop and point directly to the next open problems.

First, in rank six and above, there are five partitions of $6$ where condition~(H) fails (carrying at least two parts of size $\ge 2$): $4+2$, $3+3$, $3+2+1$, $2+2+2$, and $2+2+1+1$. In ranks four and five, the exterior square $\wedge^2$ alone sufficed to isolate every determinant character and cancel the single unknown mixed tensor $A\otimes B$, aided by the accidental rank-three duality $\wedge^2 B = b B^\vee$. Beyond rank five, the partition $4+2$ loses this rank-three duality on its four-dimensional summand, $3+3$ leaves a three-dimensional dual $aA^\vee$ rather than a one-dimensional determinant character after cancelling $bB^\vee$, $3+2+1$ couples a triple, a plane, and a line with independent twists, $2+2+2$ introduces two independent twist discrepancies $x,y\in\widehat{H/J}$ across three planes so a single twisted exterior square cancels only one mixed pair at a time, and $2+2+1+1$ introduces a second line; meanwhile, higher exterior powers $\wedge^3$ lack the unconditional Rankin--Selberg/Shahidi nonvanishing and pole classification available for $\wedge^2$ via~\cite{Sh,Be,Ta}. This marks the immediate frontier beyond rank five:

\begin{openquestion}\label{oq:rank6}
Can virtual identities involving higher exterior powers, Rankin--Selberg convolutions against auxiliary low-rank descents, or trace-formula comparisons eliminate multi-character twist discrepancies across the rank-six partitions $4+2$, $3+3$, $3+2+1$, $2+2+2$, and $2+2+1+1$, extending Theorem~\ref{thm:A} unconditionally to $\GL_6$ and beyond?
\end{openquestion}

Second, the automorphic irreducibility conjecture predicts that every regular algebraic cuspidal representation of $\GL_n$ over a totally real or CM field has an irreducible attached Galois representation at every prime (and in particular satisfies condition~(H) whenever its base change to $L$ has irreducible constituents). Even independently of Galois irreducibility, full Langlands functoriality predicts that neither condition~(H) nor the totally real/CM restriction on the fields should be necessary for solvable base change or automorphic induction:

\begin{conjecture}[Full solvable Langlands functoriality]\label{conj:all-rank}
Let $L/F$ be any finite solvable Galois extension of number fields and $E$ any intermediate field. Every cuspidal automorphic representation of $\GL_n(\mathbb{A}_F)$ admits a strong isobaric base change to $E$ satisfying~\eqref{eq:bc-def}, and every cuspidal automorphic representation of $\GL_m(\mathbb{A}_E)$ admits a strong isobaric automorphic induction to $F$ satisfying~\eqref{eq:ind-def}.
\end{conjecture}

Third, in Proposition~\ref{prop:fin-twist}(2) and Theorem~\ref{thm:st-cheb}, Brauer induction yields meromorphy and nonvanishing on $\RePart s\ge 1$ for every finite twist $L_{F,\mathrm{fin}}(s,\pi\otimes\rho)$ factoring through $\Gal(L/F)$, which is enough for Wiener--Ikehara equidistribution, but non-monomial representations $\rho$ introduce negative coefficients in Brauer induction whose denominator factors could potentially vanish inside the critical strip $0<\RePart s<1$:

\begin{openquestion}\label{oq:entire-twists}
For a regular algebraic cusp $\pi$ of rank $n\ge 2$ over $F$ admitting strong cuspidal base change to every intermediate field of a solvable Galois extension $L/F$, is $L_{F,\mathrm{fin}}(s,\pi\otimes\rho)$ entire for every irreducible representation $\rho$ of $\Gal(L/F)$, without restricting $\rho$ to monomial representations?
\end{openquestion}

\appendix

\section{Projective types of central extensions of \texorpdfstring{$A_5$}{A5}}\label{app:a5-types}

This appendix supplies the self-contained finite-group classification used in the proof of Lemma~\ref{lem:a5-auto} to account for arbitrary central kernels $Z$ in~\eqref{eq:a5-ext}.

\begin{proposition}\label{prop:a5-types}
Let $1\to Z\to H\to A_5\to 1$ be a finite central extension ($Z\subseteq Z(H)$). Let $J$ be the fibre product over $A_5$ of $H$ with the two $\SU_2$-double covers of $A_5$ arising from its two inequivalent embeddings into $\SO_3(\mathbb{R})=\PU_2$, and let $U,V$ be the two-dimensional representations of $J$ afforded by the two projections to $\SU_2$. Let $\kappa\in Z\times\{\pm 1\}^2$ be the commutator of lifts to $J$ of two independent generators of a Klein four subgroup of $A_5$. Then every irreducible complex representation of $H$, pulled back to $J$, is isomorphic up to twisting by a linear character of $J$ to one of the nine representations grouped by the scalar action of $\kappa$:
\begin{equation}\label{eq:a5-table}
\begin{array}{c|l}
\text{action of }\kappa & \text{representations} \\ \hline
+1 & 1,\ \Ad U,\ \Ad V,\ U\otimes V,\ \Sym^4 U \\
-1 & U,\ V,\ \Sym^3 U,\ U\otimes\Ad V.
\end{array}
\end{equation}
\end{proposition}

\begin{proof}
Let $A_5$ act by even permutations on the four-dimensional real hyperplane $\{(x_1,\ldots,x_5)\in\mathbb{R}^5 : \sum x_i=0\}$. This orthogonal action preserves orientation, so the self-dual and anti-self-dual summands of its exterior square define two homomorphisms $A_5\to\SO_3(\mathbb{R})=\PU_2$. On a rotation in $\SO_4(\mathbb{R})$ with plane angles $\alpha,\beta$, taking wedges of eigenvectors gives induced rotation angles $\alpha+\beta$ and $\alpha-\beta$. Evaluating on a $5$-cycle (angles $2\pi/5$ and $4\pi/5$) shows that both maps are nontrivial, hence faithful by simplicity of $A_5$, with their traces on the two $5$-cycle conjugacy classes interchanged. Pulling back $\SU_2\to\SO_3(\mathbb{R})$ along these two maps yields the two double covers defining $J$.

The central kernel of $J\to A_5$ is $C=Z\times\{\pm 1\}^2$. Choose independent generators of a Klein four subgroup $V_4\subset A_5$ and let $\kappa$ be the commutator of any two lifts to $J$. Then $\kappa\in C$ and $\kappa^2=1$, because the squares of the lifts are central. Its image in each $\SU_2$-factor is $-1$: lifts of two distinct commuting half-turns cannot commute in $\SU_2$, since otherwise they would lie in a common maximal torus and project to the same half-turn.

A character $\psi$ of $C$ extends to a linear character of $J$ if and only if $\psi(\kappa)=1$. Necessity is immediate since $\kappa\in[J,J]$. For sufficiency, the preimage of $V_4$ in $J$ has commutator subgroup generated by $\kappa$, so $\psi$ extends to that preimage by abelian character extension; it likewise extends to the preimages of cyclic subgroups of orders $3$ and $5$ (which are abelian). Inducing these three extensions to $J$ and taking determinants gives linear characters of $J$ whose restrictions to $C$ are $\psi^{15}$, $\psi^{20}$, and $\psi^{12}$ (as central elements act by the same scalar on every coset). Since $\gcd(15,20,12)=1$, $\psi$ extends to $J$.

Write $a,b$ for the traces of $\Ad U,\Ad V$ on $A_5$. The conjugacy classes of $A_5$ of element orders $1,2,3,5,5'$ have sizes $1,15,20,12,12$. On the first three classes both $a$ and $b$ take values $3,-1,0$; on the two order-$5$ classes they take the two roots of $X^2-X-1$ in opposite order. For each of the nine entries in~\eqref{eq:a5-table}, the squared absolute trace $|\tr|^2$ is constant on fibres over $A_5$. Using $|\tr U|^2=1+a$ and the determinant-one symmetric-power recursion, these nine functions in the order of~\eqref{eq:a5-table} are
\[
 1,\quad a^2,\quad b^2,\quad (1+a)(1+b),\quad (a^2-a-1)^2,\qquad
 1+a,\quad 1+b,\quad (1+a)(a-1)^2,\quad (1+a)b^2.
\]
Weighting by the class sizes $(1,15,20,12,12)$, each function averages to $1$ over $A_5$ (for instance, $(1+a)b^2$ contributes $(36,0,0,12,12)$, summing to $60$). Hence all nine representations are irreducible. Within either row of~\eqref{eq:a5-table}, the only equal dimensions are $(\Ad U,\Ad V)$ and $(U,V)$, which are distinguished by their absolute traces even up to scalar twists.

Given any central character $\psi$ of $C$, select the row of~\eqref{eq:a5-table} matching the sign $\psi(\kappa)$. By the extension criterion above, each entry in that row can be twisted by a linear character of $J$ to acquire central character $\psi$. The sums of squares of dimensions in the two rows are $1^2+3^2+3^2+4^2+5^2=60$ and $2^2+2^2+4^2+6^2=60=[J:C]$, exhausting all irreducibles of $J$ with central character $\psi$ inside $\Ind_C^J\psi$. Every irreducible of $H$ pulled back to $J$ therefore appears as a linear-character twist of one entry of~\eqref{eq:a5-table}.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\end{document}